\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=25mm,right=25mm,top=27mm,bottom=27mm,includeheadfoot]{geometry}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{passage}{RGB}{0,90,158}
\definecolor{contrast}{RGB}{183,66,19}
\definecolor{context}{RGB}{119,127,135}
\definecolor{guide}{RGB}{133,143,151}
\tikzset{
  route/.style={draw=passage,line width=1.2pt,line cap=round,line join=round},
  alternate/.style={draw=contrast,line width=1.1pt,dash pattern=on 3.2pt off 2pt},
  critical/.style={draw=context,line width=.68pt},
  axis/.style={draw=context,line width=.46pt,-{Stealth[length=3.7pt]}},
  level/.style={draw=guide,line width=.52pt,dash pattern=on 2.2pt off 1.9pt},
  direction/.style={postaction={decorate},decoration={markings,
      mark=at position #1 with {\arrow{Stealth[length=5.5pt,width=5.1pt]}}}},
  landmark/.style={circle,inner sep=1.35pt,fill=black},
  panel/.style={font=\small\sffamily,align=center,inner sep=1pt},
  marklabel/.style={font=\small,inner sep=1.7pt}
}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Haibo Lu},pdftitle={The longest-period canard in Li\'enard systems with an additive bias}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\Bi}{\operatorname{Bi}}
\newcommand{\dd}{\,d}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\calO}{\mathcal O}
\newcommand{\calR}{\mathcal R}
\newcommand{\calK}{\mathcal K}
\newcommand{\calG}{\mathcal G}
\newcommand{\calD}{\mathcal D}
\newcommand{\calA}{\mathcal A}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\title[The longest-period canard in Li\'enard systems]{The longest-period canard in Li\'enard systems with an additive bias}
\author{Haibo Lu}
\thanks{Shanghai Institute of Technology, Shanghai, China. Email: \href{mailto:luhaibo1985@gmail.com}{luhaibo1985@gmail.com}.}
\date{December 22, 2026}
\begin{document}
\begin{abstract}
Which van der Pol cycle takes longest as the bias varies over
the symmetry half-line $a\ge-1/2$?
For every sufficiently small time-scale ratio $\eps>0$, we prove
that a unique pair of bias and cycle attains the maximum.
The planar limit follows the repelling branch to the upper fold,
as conjectured by De Maesschalck and Desroches. After blow-up,
we find an equatorial arc followed by the attracting Airy solution
in place of the predicted direct passage.
For a class of smooth Li\'enard systems with two quadratic folds
and additive bias, we give a finite-order sign condition on slow
travel times. For all sufficiently small $\eps>0$ this
condition yields one or two local period maxima near the
transition from headless canards to canards with a head. We
prove that two such peaks differ in height, realize both
orderings with polynomials and give integral tests for global
uniqueness on a prescribed bias interval.
\end{abstract}
\maketitle
\section*{Introduction}

Consider the van der Pol oscillator in the form used by
De Maesschalck and Desroches \cite[(1.7)]{DD},
\[
 \dot x=y-F(x),\qquad \dot y=\eps(a-x),\qquad
 F(x)=\frac{x^2}{2}+\frac{x^3}{3},\qquad a\ge-1/2.
\]
Fix a small $\eps>0$. As the bias $a$ varies, which periodic
orbit takes longest to complete one circuit?

We compare pairs $(a,\calO)$, where $\calO$ is a nonconstant
periodic orbit at $a$, with time translates identified. We
write $T$ for its least positive period and $P=\eps T$ for
the same period in slow time. The reflection
$(x,y,a)\mapsto(-1-x,1/6-y,-1-a)$ preserves time, which
explains the restriction to one half-line. For each fixed
$-1/2\le a<0$ the unique limit cycle is hyperbolic and
attracting \cite[\S1.4]{DD}.

In 2013 De Maesschalck and Desroches \cite[Definition~3.1]{DD}
called a family of isolated cycles a \emph{maximal canard} if
for each sufficiently small $\eps>0$ its member has greatest
period among all pairs at that $\eps$. Guided by numerical
continuation, they conjectured uniqueness and predicted two
limits as $\eps\to0$, one in the plane and one after magnifying
the jump \cite[\S3.2.3, Fig.~3.4]{DD}.

We prove that for every sufficiently small $\eps>0$ exactly
one pair with $a\ge-1/2$ maximizes $T$. We recover the predicted
planar limit. On magnifying the jump, however, we find an equatorial
arc that collapses to a point in the plane. We then show how a
change in the slow equation alone can produce two local maxima
of $T$. We compare their heights and give sufficient conditions
for the higher peak to be the global maximum.

\subsection*{A longer path can take less time}
At $\eps=0$ the fast motion is horizontal. Its equilibria
form the cubic $y=F(x)$ in Figure~\ref{fig:routes}, with folds
at the origin and $(\ell,h)=(-1,1/6)$. For $0<y<h$ write
$L(y)<M(y)<R(y)$ for the three roots of $F(x)=y$. Since the
fast linearization is $-F'(x)$, the outer branches $L,R$ attract
and the middle branch $M$ repels.

\begin{figure}
\centering
\begin{tikzpicture}[every node/.style=marklabel]
  \pgfmathsetmacro{\leftroot}{(-1-sqrt(3))/2}
  \pgfmathsetmacro{\rightroot}{(-1+sqrt(3))/2}
  \def\heightat#1{((#1)*(#1)*(3+2*(#1)))}
  \def\controlpoint#1#2{({(2*(#1)+(#2))/3},
      {\heightat{#1}+2*(#1)*(1+(#1))*((#2)-(#1))})}
  \def\cubic#1#2{(#1,{\heightat{#1}})
       .. controls \controlpoint{#1}{#2} and \controlpoint{#2}{#1}
       .. (#2,{\heightat{#2}})}
  \foreach \i/\start/\stop/\titletext in
     {0/-.5/\rightroot/{(a) Headless},
      1/-1/.5/{(b) Transition $\Gamma$},
      2/-.5/.5/{(c) With a head}} {
    \begin{scope}[xshift=\i*4.2cm,x=1.59cm,y=2.45cm]
      \draw[axis] (-1.58,0) -- (.65,0) node[below right,inner sep=1pt] {$x$};
      \draw[axis] (0,-.065) -- (0,1.13) node[above] {$y$};
      \draw[critical] \cubic{-1.5}{-1};
      \draw[critical] \cubic{-1}{0};
      \draw[critical] \cubic{0}{.535};
      \draw[route,direction=.57] \cubic{0}{\start};
      \draw[route,direction=.46] \cubic{\stop}{0};
      \ifnum\i=0
        \draw[alternate,direction=.43] (-.5,.5) -- (\rightroot,.5);
        \node[above] at (-.25,.56) {$\lambda$};
      \else
        \draw[alternate,direction=.48] (-1,1) -- (.5,1);
        \ifnum\i=1
          \node[landmark,label=above:{$(\ell,h)$}] at (-1,1) {};
          \node[landmark,label=above:{$(r,h)$}] at (.5,1) {};
          \node[landmark,label=below left:{$0$}] at (0,0) {};
        \else
          \draw[alternate,direction=.52] (-.5,.5) -- (\leftroot,.5);
          \draw[route,direction=.52] \cubic{\leftroot}{-1};
          \node[below] at (-1.04,.45) {$\lambda$};
        \fi
      \fi
      \node at (-1.54,.70) {$L$};
      \node at (-.68,.33) {$M$};
      \node at (.615,.55) {$R$};
      \node[panel] at (-.46,-.32) {\titletext};
    \end{scope}
  }
\end{tikzpicture}
\caption{Slow arcs (solid) and jumps (dashed) of singular van der
Pol cycles, with $\lambda=h/2$ in (a) and (c).}
\label{fig:routes}
\end{figure}

A canard cycle approaches the lower fold along an attracting
branch, then stays close to the repelling branch for an interval
of slow time. Kuehn \cite[\S1]{Kuehn} calls a trajectory common
to the extended attracting and repelling slow manifolds a
\emph{maximal canard}. We use \emph{longest-period canard}
for the time criterion of \cite[Definition~3.1]{DD}.

During a canard explosion an exponentially small change in
bias can change the length of the repelling arc by order one.
Krupa and Szmolyan \cite[Theorems~3.3--3.4, \S6]{KS} describe
this transition for van der Pol. At the limiting bias $a=0$
the singular paths combine slow motion on the cubic, governed
by $dy/d(\eps t)=-x$, with horizontal jumps.

From the origin the orbit climbs $M$ to height $\lambda$.
A headless canard jumps right to $R$ and returns to the origin.
A canard with a head jumps left to $L$, climbs to $h$ and jumps
to $(r,h)$, where $r=1/2$, before descending along $R$.
As $\lambda\uparrow h$ both paths tend to the transitory canard
cycle $\Gamma$ of Figure~\ref{fig:routes}(b)
\cite[\S1, Fig.~2]{DMR}, \cite[pp.~305--341]{DMRbook}.

Which path takes longest? The jumps take zero slow time in
the limit. A headless path with $\lambda<h$ omits parts of
both the ascent and the descent of $\Gamma$. A path with a
head travels farther to the left, but replaces the ascent on
$M$ above $\lambda$ by a faster ascent on $L$, since
$-L(y)>-M(y)>0$. Thus $\Gamma$ takes longest among these paths.
Its slow time is
\[
       P_0=\int_r^\ell\frac{F'(x)}{-x}\dd x
           =\int_{-1}^{1/2}(1+x)\dd x=\frac98.
\]
De Maesschalck and Desroches \cite[\S1.4]{DD} already pointed
out that the slow times indicate at least one local maximum
near $\Gamma$. A numerical example with a single peak appears
in \cite[\S2.3, Fig.~3(a)]{KDK}.

\subsection*{What happens at the jump?}
Many cycles converge to $\Gamma$ with exponentially close
biases. To distinguish their periods we use the geometry of the
jump to parametrize the cycles. We prescribe a point near the
upper fold and determine the bias by closing the orbit at the
lower fold. At a fixed $x_e$ just to the right of $\ell$ we
record the height $e$ of the rightward exit. If the orbit
crosses $x=\ell$ to the left before exiting, we also record
the depth $d=h-y$ at that crossing (Figure~\ref{fig:geometry}(a)).

\begin{figure}
\centering
\input{figures/paths}
\begin{tikzpicture}[every node/.style=marklabel]
  \begin{scope}[x=1.12cm,y=1.08cm]
    \draw[critical,domain=-1.94:1.94,samples=101]
          plot (\x,{-.68*(\x)*(\x)});
    \draw[level] (-2.22,0) -- (2.25,0) node[right] {$h$};
    \draw[level] (0,.98) -- (0,-2.42) node[below] {$x=\ell$};
    \draw[level] (1.74,0) -- (1.74,1.22);
    \draw[route,direction=.65]
      (1.81,-2.56) .. controls (1.67,-2.20) and (1.50,-1.91) .. (1.29,-1.74)
      .. controls (.97,-1.50) and (.45,-1.515) .. (0,-1.451);
    \draw[route,direction=.43]
      (0,-1.451) .. controls (-.70,-1.35) and (-1.30,-1.34) .. (-1.30,-1.1492)
      .. controls (-1.30,-.92) and (-1.035,-.46) .. (-.81,-.158);
    \draw[route,direction=.58]
      (-.81,-.158) .. controls (-.54,.203) and (-.23,.56) .. (.27,.72)
      .. controls (.77,.88) and (1.29,.91) .. (1.74,.93)
      .. controls (1.98,.94) and (2.17,.947) .. (2.32,.95);
    \node[landmark,label=above right:{$(\ell,h)$}] at (0,0) {};
    \node[landmark] at (0,-1.451) {};
    \node[landmark,label=above:{$(x_e,e)$}] at (1.74,.93) {};
    \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]},line width=.56pt]
        (0,-.085) -- node[right] {$d$} (0,-1.365);
    \node at (-1.95,-1.68) {$L$};
    \node at (1.95,-1.68) {$M$};
    \node[panel] at (0,-3.10) {(a) Crossing and exit (schematic)};
  \end{scope}
  \begin{scope}[shift={(6.50,-.73)},x=2.02cm,y=2.02cm]
    \draw[critical] (0,0) circle[radius=1];
    \draw[route,direction=.54] (-24.4698:1)
                  arc[start angle=-24.4698,end angle=-155.5302,radius=1];
    \draw[route,direction=.52] plot coordinates {\pathAi};
    \draw[alternate,direction=.47] plot coordinates {\pathBi};
    \node[landmark,label=left:{$L$}] at (-.91018,-.414214) {};
    \node[landmark,label=right:{$M$}] at (.91018,-.414214) {};
    \node[landmark,label=right:{$+x$}] at (1,0) {};
    \node[text=passage] at (-.20,.76) {$\Ai$};
    \node[text=contrast] at (.265,-.153) {$\Bi$};
    \node[text=passage,font=\footnotesize\sffamily] at (0,-.693) {equator};
    \node[panel] at (0,-1.296) {(b) Magnified fold};
  \end{scope}
\end{tikzpicture}
\caption{(a) Crossing depth $d$ and exit height $e$.
(b) The selected limit (solid) and one direct passage
(dashed, $\Bi$).}
\label{fig:geometry}
\end{figure}

The fold is quadratic, so we set $x=\ell+\delta X$ and
$y=h+\delta^2v$. The factors in $\dot X$ and $\dot v$ are
$\delta$ and $\eps/\delta^2$, respectively. Choosing
$\delta=\eps^{1/3}$ gives the Riccati equation in the limit,
\[
 \frac{dX}{dv}=\frac{v+X^2/2-\delta X^3/3}{1+a-\delta X}
              \ \longrightarrow\ v+X^2/2
\]
on compact sets as $\eps\to0$, $a\to0$. In Figure~\ref{fig:geometry}(b)
the disk represents the $(X,v)$ plane. Its rim records the
directions at infinity defined in \eqref{eq:rays}.
As $v\to-\infty$, the ratio $X/\sqrt{-v}$ tends to $\sqrt2$
in direction $M$ and to $-\sqrt2$ in direction $L$.
The family of possible passages through the blown-up jump
point also occurs in the study of how many cycles can coexist
at a given bias \cite[\S2, Fig.~4]{DMR}.

De Maesschalck and Desroches \cite[\S3.2.3, Fig.~3.3(b)]{DD}
predicted a passage from $M$ through the interior directly to
the outgoing horizontal direction $+x$. They left the choice
of Riccati orbit open. The dashed curve in
Figure~\ref{fig:geometry}(b), computed from the Airy function
$\Bi$, illustrates one possibility.

What rules out a direct passage in the limit? Raising the exit
adds time near $x=-1$ and on the return near $x=1/2$. The
limiting slow vertical speeds are $1$ and $-1/2$, so the two
contributions per unit height are $1$ and $2$. In
Section~\ref{sec:hemisphere} we prove that $dP/de\to3$ along the
curve of closed orbits for any sequence approaching $\Gamma$
with a direct limiting passage. Thus the period is still increasing.

At the maximum the crossing depth $d$ has order
$(\eps\log(1/\eps))^{2/3}$. The excursion to the left shrinks
in the plane, with $(\ell-\min x)^3\sim\eps\log(1/\eps)$.
Yet the rescaled crossing height $-d/\delta^2$ tends to $-\infty$.
We show that $X/\sqrt{-v}$ takes every value strictly between
$\sqrt2$ and $-\sqrt2$ at heights $v$ tending to $-\infty$.
This accounts for the arc of the rim from $M$ to $L$. From $L$ there is a
unique Riccati orbit tracking the attracting branch as
$v\to-\infty$ \cite[Proposition~2.3]{KSfold}. It is given by
the Airy function $\Ai$. Thus the planar limit is $\Gamma$ as
in \cite[Fig.~1.2(c)]{DD}, while the magnified limit follows
the two-part path in \cite[Fig.~3.3(a)]{DD}
(Theorem~\ref{th:lift}).

De Maesschalck and Desroches also asked how many critical
periods occur near $\Gamma$ and how the maximum grows
\cite[\S3.2.3]{DD}. Here the slow times per unit height on
$M$ and $L$ differ by $(M-L)/(LM)\sim M-L$ as $y\uparrow h$.
This is the case $n=0$ of Theorem~\ref{th:main}, which gives
just one stationary period near $\Gamma$. It is a nondegenerate
maximum on an attracting cycle at $a\sim-\eps$.
Corollary~\ref{cor:vdp} gives the corrections of orders
$\eps^{-1/3}$ and $\log(1/\eps)$ to $9/(8\eps)$.

Brizard and Carrico \cite[(53), (68)]{BC} give approximations
for the relaxation period and the bias of the canard transition.
An expansion in powers of $\eps$ locates the transition,
but all cycles near $\Gamma$ share the same bias expansion
to every order (Lemmas~\ref{lem:match} and~\ref{lem:charts}).

\subsection*{How a second peak can arise}
Does the geometry of the transition itself imply a single peak?
Carmona, Fern\'andez-Garc\'ia and Teruel
\cite[Theorems~3.4--3.5]{CFT} prove unimodality as a function of
cycle width on the canard interval of a piecewise linear model
with a flat slow manifold. They also distinguish the longest
cycle from their geometrically defined maximal canard.
To test the role of the slow speed in a smooth system we keep
the fast equation and consider the Li\'enard family
\[
         \dot x=y-F(x),\qquad \dot y=\eps(a-\psi(x)).
\]
Changing $\psi$ preserves the fast paths and changes the slow
time per unit height, $1/|a-\psi(x)|$ where $\psi(x)\ne a$.
For the period comparison we fix smooth $F,\psi$ and a compact
bias interval $I$ with zero in its interior. As before, $F$ has only
two critical points, a quadratic maximum at $\ell<0$ and a
quadratic minimum at $0$, with $F(0)=0$ and $F(\ell)=h$.
We require $F(x)\to\pm\infty$ as $x\to\pm\infty$, respectively,
and $\psi(0)=0$. For each $a\in I$ the equation $\psi(x)=a$
must have just one real root $x_a$, with $x_a>\ell$ and
$\psi'(x_a)>0$. By rescaling we may take $-F''(\ell)=-\psi(\ell)=1$.

We retain $L,M,R$ and $\Gamma$ for the branches and transitory
cycle. At $a=0$ the time per unit height on $M,L$ is
$g(x)=-1/\psi(x)$. We assume that the divided difference
of the two densities has finite order at the upper fold,
\[
  \frac{g(M(y))-g(L(y))}{M(y)-L(y)}\sim B(h-y)^n
  \quad(y\uparrow h),\qquad B>0,\quad n=0,1,\ldots .
\]
For every sufficiently small $\eps>0$ the pairs in a fixed
neighborhood of $(0,\Gamma)$ lie on one smooth curve. We prove
that $T$ restricted to this curve has at most three critical
points there counted with multiplicities. There are one or
two local maxima. At each maximum $a$ is a regular coordinate
and $T_{aa}<0$. If there are two maxima, their heights differ
(Theorem~\ref{th:main}). In Theorem~\ref{th:examples} we obtain
two peaks for the van der Pol cubic by replacing $\psi=x$ with
a polynomial $\psi_b$ of degree $13$, for each fixed $3\le b\le4$.

To understand the two peaks, consider a cycle that crosses
$x=\ell$ to the left. A higher exit adds time, but the longer
the cycle follows $L$, the less its exit height responds to
changes in the crossing depth $d$. At $y=h-D$ the fast
contraction rate on $L$ is $F'(L(h-D))\sim\sqrt{2D}$ and the
slow vertical speed tends to one. Integrating the leading
contraction rate suggests the variable
\[
            w=\frac1\eps\int_0^d\sqrt{2D}\dd D
              =\frac{2\sqrt2}{3\eps}\,d^{3/2}.
\]
All critical points near $(0,\Gamma)$ satisfy $d\to0$ and
$d/\delta^2\to\infty$. In this range we differentiate along
the curve of pairs, allowing $a$ to vary, and obtain
\[
 \frac12\frac{dT}{dw}=\calG-\Pi(d,\eps)+o(V),\qquad
 \Pi=Bd^n+\beta\eps d^m+\gamma\eps^{p+1}.
\]
Here $\calG$ is the positive contribution from the exit and
$\Pi$ describes the change in time below $h$. Either or both
of the last two terms of $\Pi$ may be absent. The coefficients
and integer exponents $m\ge0$, $p\ge1$ depend on finitely many
derivatives at the folds. We write $V$ for the sum of the
absolute values of the terms present in $\Pi$.

When $w\to\infty$ with $w=O(\log(1/\eps))$, $\calG$ is
asymptotic to a positive constant times $\exp(-w)/\delta$.
A single term dominates $\Pi$. As $w$ increases by one, the
relative change in this term tends to zero, whereas
$\calG(w+1)/\calG(w)\to\exp(-1)$. We prove that $T_w$ has at
most one zero on this scale. For $n=0$ we have $\Pi=B$
and exactly one peak. For van der Pol, $B=1$ and
the peak occurs at $w=\log(1/\delta)+O(1)$.

The contribution $-Bd^n$ comes from replacing part of the
ascent on $M$ by a faster ascent on $L$. For larger $n$ it
can be so small that two corrections matter. The orbit leaves
$y=F(x)$ during the crossing, so even the part of $g$ common
to $M$ and $L$ can affect the period. This gives $\beta\eps d^m$.
The bias needed to close the orbit can contribute $\gamma\eps^{p+1}$.
With an additive bias these are the only further terms needed
at leading order. After $\calG$ becomes negligible, the three
terms in $\Pi$ can cancel at most twice. We estimate the error
through two derivatives in $\log d$ to count critical points
even near a double root.

\subsection*{Which peak is higher?}
Fix $b\in[3,4]$ and vary $a$. For the polynomials $\psi_b$
defined in \eqref{eq:example}, $n=4$ and
\[
         \Pi=d^4-(1+b)\eps d^2+b\eps^2
             =(d^2-\eps)(d^2-b\eps).
\]
At the shallow peak the exit term balances $b\eps^2$ at
depth $d_{\log}$ of order $(\eps\log(1/\eps))^{2/3}$.
For $d=\sqrt\eps\,u$ and fixed $u>0$ away from the roots,
$P_d$ has the sign of $-(u^2-1)(u^2-b)$. There is a minimum
near $u=1$ and a second maximum near $u=\sqrt b$.
At and between the peaks the cycles repel and $a$ is a
regular coordinate. Figure~\ref{fig:peaks}(a) sketches the
slow periods $P_{\log}$ and $P_{\rm deep}$ at the two peaks
for $b=3$.

\begin{figure}
\centering
\begin{tikzpicture}[every node/.style=marklabel]
  \begin{scope}[x=1cm,y=1cm]
    \draw[axis] (0,0) -- (5.32,0) node[right] {$d$};
    \draw[axis] (0,0) -- (0,3.14) node[above] {$P$};
    \draw[level] (.94,0) -- (.94,2.62) -- (4.12,2.62);
    \draw[level] (2.48,0) -- (2.48,.80);
    \draw[level] (4.12,0) -- (4.12,2.02);
    \draw[route]
       (.14,.6) .. controls (.43,1.66) and (.51,2.62) .. (.94,2.62)
       .. controls (1.58,2.62) and (1.75,.80) .. (2.48,.80)
       .. controls (3.18,.80) and (3.50,2.02) .. (4.12,2.02)
       .. controls (4.59,2.02) and (4.92,1.36) .. (5.13,.58);
    \fill[passage] (.94,2.62) circle[radius=2.2pt];
    \fill[passage] (4.12,2.02) circle[radius=1.9pt];
    \node[above] at (.94,2.70) {$P_{\log}$};
    \node[above] at (4.12,2.07) {$P_{\rm deep}$};
    \node at (.94,-.29) {$d_{\log}$};
    \node at (2.48,-.29) {$\sim\sqrt{\eps}$};
    \node at (4.12,-.29) {$\sim\sqrt{3\eps}$};
    \node at (.48,.30) {$+$};
    \node at (1.71,.30) {$-$};
    \node at (3.30,.30) {$+$};
    \node at (4.67,.30) {$-$};
    \node[panel] at (2.56,-.82) {(a) Period at $b=3$ (schematic)};
  \end{scope}
  \begin{scope}[shift={(7.05cm,1.55cm)},x=4.34cm,y=1cm]
    \def\coeff#1{(16*sqrt(2)/231)*sqrt((3+#1)^3*sqrt(3+#1))*(3*(#1)-2)}
    \draw[axis] (0,-1.55) -- (1.10,-1.55) node[right] {$b$};
    \draw[axis] (0,-1.55) -- (0,1.59) node[above] {$S(b)$};
    \foreach \v in {-1,0,1}{
        \draw[context] (-.014,\v) -- (0,\v);
        \node[left] at (-.021,\v) {$\v$};
    }
    \draw[level] (0,0) -- (1.06,0);
    \draw[level] ({2/3},0) -- ({2/3},-1.55);
    \draw[route,domain=0:1,samples=129] plot (\x,{\coeff{\x}});
    \fill[passage] (0,{\coeff{0}}) circle[radius=1.7pt];
    \fill[passage] (1,{\coeff{1}}) circle[radius=1.7pt];
    \node[fill=contrast,inner sep=2.0pt,rotate=45] at ({2/3},0) {};
    \draw[contrast,line width=.6pt] (.51,.48) -- (.64,.075);
    \node[font=\footnotesize\sffamily,align=center] at (.39,.82)
          {next term\\decides};
    \foreach \t/\labeltext in {0/3,0.666667/{11/3},1/4} {
      \draw[context] (\t,-1.55) -- (\t,-1.615);
      \node at (\t,-1.84) {$\labeltext$};
    }
    \node[panel] at (.50,-2.37) {(b) Scaled difference as $\eps\to0$};
  \end{scope}
\end{tikzpicture}
\caption{(a) Two peaks and the signs of $P_d$ at $b=3$
(schematic). (b) Coefficient $S(b)$ of $\eps^{11/4}$
in $P_{\rm deep}-P_{\log}$.}
\label{fig:peaks}
\end{figure}

All critical cycles near $\Gamma$ have the same magnified limit
(Theorem~\ref{th:lift}) and the same expansion of $T$ through
the logarithmic term in \eqref{eq:time}. By integrating $P_d$
between the peaks (Sections~\ref{sec:order} and
\ref{sec:polynomial}) we obtain
\begin{equation*}\tag{S}\label{eq:peakdifference}
 S(b):=\lim_{\eps\downarrow0}
       \frac{P_{\rm deep}-P_{\log}}{\eps^{11/4}}
       =\frac{16\sqrt2}{231}b^{7/4}(3b-11).
\end{equation*}
For each fixed $b\ne11/3$ and sufficiently small $\eps>0$,
the deeper peak is higher precisely when $S(b)>0$
(Figure~\ref{fig:peaks}(b)). At $b=11/3$ the time lost
before the minimum and the time regained after it balance
to leading order. The limiting integral starts at $u=0$,
but the actual comparison starts at the shallow peak.
Omitting the short interval up to that peak removes a
negative contribution. The resulting positive logarithmic
correction gives the deeper peak the longer period
(Lemma~\ref{lem:ordering}).

More generally, whenever there are two maxima, the first has
depth of order $(\eps\log(1/\eps))^{2/3}$ and the second of
order $\eps^\alpha$ for some $0<\alpha<2/3$. To order the
peaks we need only a finite number of coefficients in the
expansion of the integrated derivative. If they all vanish,
the positive logarithmic term from the shallow endpoint
decides the comparison.

\subsection*{When is the highest peak global?}
The two strict inequalities in \eqref{eq:gaps} suffice for
the highest peak near $\Gamma$ to be the unique maximum over
all pairs with $a\in I$. The first requires that at zero bias
a switch from $M$ to $L$ at any height $0\le\lambda<h$ shorten
the ascent. At $\lambda=0$ this compares the relaxation cycle
on the two outer branches with $\Gamma$. The second requires
that the relaxation cycle at the lower endpoint of $I$ also
take less slow time than $\Gamma$ at zero bias. Convexity then
gives the same bound for the intervening biases. We classify
the limiting paths and bound the time near the equilibrium to
prove a strict gap away from the transition.

For each fixed $b$ the polynomial examples pass both tests on
some fixed interval $I_b$ about zero. The higher peak is then
the unique global maximum on $I_b$ for all sufficiently small
$\eps>0$. For van der Pol the tests hold on $[-1/2,1/2]$
and a divergence argument excludes cycles for $a\ge0$. This
proves global uniqueness on the entire half-line $a\ge-1/2$.

\noindent\textbf{Organization.}
After stating the results in Section~\ref{sec:results}, we
bound the periods of distant cycles in Section~\ref{sec:global} and
construct the cycles near $\Gamma$ in Sections~\ref{sec:close}
and \ref{sec:pass}. We compute the period derivative in
Section~\ref{sec:variation}, count its zeros in
Section~\ref{sec:count} and compare maxima in Section~\ref{sec:order}.
Section~\ref{sec:applications} gives the common period expansion
and the cubic applications.

\noindent\textbf{Conventions and notation.}
Smooth means $C^\infty$. A dot denotes differentiation in
the time of \eqref{eq:system}. We hold $\eps$ fixed when
differentiating with respect to a section coordinate.
We compare orbits in Hausdorff distance and biases in ordinary
distance.

All limits concern $\eps\downarrow0$ unless specified otherwise.
For positive quantities, $f\asymp g_1$ means that their ratio
is bounded above and away from zero. Constants in estimates may
change between occurrences. Polynomial bounds are bounds by
$C\eps^{-N}$ for a fixed $N$, and exponentially small errors
are $O(e^{-c/\eps})$ with $c>0$.

\section{The Li\'enard family and the main results}\label{sec:results}

We use the slow speed near the folds to bound the number of
critical periods. To exclude competitors away from $\Gamma$
we compare travel times over whole slow arcs.

\subsection{Travel times on the three branches}
We consider the family
\begin{equation}\label{eq:system}
 \dot x=y-F(x),\qquad \dot y=\eps q_a(x),\qquad
 q_a(x)=a-\psi(x),\quad \eps>0 .
\end{equation}
Thus $\ddot x+F'(x)\dot x+\eps(\psi(x)-a)=0$.
For fixed $\eps$ we compare pairs $(a,\calO)$ with $\calO$ a
nonconstant periodic orbit at $a$, identifying time translates.
We write $T$ for the least positive period and $P=\eps T$.
On each part of the orbit
where $q_a\ne0$ we integrate the signed density $g_a$ in the
direction of motion,
\[
           \eps\dd t=g_a(x)\dd y,\qquad g_a=1/q_a,\quad g=g_0 .
\]

Fix smooth $F,\psi$ on $\mathbb R$ and a bias interval
$I=[a_-,a_+]$ with $a_-<0<a_+$, all independent of $\eps$.
We impose the following conditions.
\begin{itemize}
\item[\textup{(H1)}] The only critical points of $F$ are a nondegenerate maximum
at $\ell<0$ and a nondegenerate minimum at $0$. We have
$F(0)=0$, $F(\ell)=h>0$ and $F(x)\to\pm\infty$ as $x\to\pm\infty$,
respectively.
\item[\textup{(H2)}] We have $\psi(0)=0$. For every $a\in I$ the equation
$\psi(x)=a$ has just one root $x_a$, with $x_a>\ell$ and
$\psi'(x_a)>0$.
\end{itemize}
In particular $x_0=0$, $dx_a/da>0$ and $q_a(x)$ has the sign
of $x_a-x$. We use units in which
\begin{equation}\label{eq:normal}
                 -F''(\ell)=q_0(\ell)=1 .
\end{equation}
For unnormalized data put $H_0=-F''(\ell)$, $Q=q_0(\ell)$,
$l=(Q/H_0^2)^{1/3}$ and $m_0=H_0l^2$. Substitution of
$x=l\hat x$, $y=m_0\hat y$, $t=(l/m_0)\hat t$ gives
\eqref{eq:system} with $\hat F=F(l\hat x)/m_0$,
$\hat\psi=\psi(l\hat x)/Q$, $\hat a=a/Q$ and the same $\eps$.
This multiplies all periods by the same positive factor $m_0/l$.

Denote the inverse branches of $F$ over $[0,h]$ by $L\le M\le R$.
Away from the folds the outer branches attract and the middle
one repels in the fast direction. As in Figure~\ref{fig:routes},
set $r=R(h)$ and write
\begin{equation}\label{eq:Gamma}
 \Gamma=\{(x,F(x)):\ell\le x\le r\}
             \ \cup\ ([\ell,r]\times\{h\}).
\end{equation}
Let $P_0$ be the slow period of $\Gamma$. At zero bias,
write $\Delta(\lambda)$ for the time lost by switching from
$M$ to $L$ at height $\lambda$, with a negative value denoting
a gain. For $a\le0$ let $P_{\rm rel}(a)$ be the time for the
ascent along $L$ and descent along $R$. Since $g_a(R(y))<0$
for $a\le0$ and $y>0$, we have
\begin{align}
 P_0&=\int_0^h\bigl(g(M(y))-g(R(y))\bigr)\dd y,\label{eq:P0}\\
 \Delta(\lambda)&=\int_\lambda^h\bigl(g(M(y))-g(L(y))\bigr)\dd y,
                  \qquad 0\le\lambda\le h,\label{eq:gap}\\
 P_{\rm rel}(a)&=\int_0^h
     \bigl(g_a(L(y))-g_a(R(y))\bigr)\dd y,\qquad a_-\le a\le0 .
 \label{eq:rel}
\end{align}
The singularities at zero are at most of order $y^{-1/2}$.
For a headless path we replace $h$ by $\lambda<h$ in
\eqref{eq:P0}. The integrand is positive, so this path takes
less time than $\Gamma$. For the other paths we require
\begin{equation}\label{eq:gaps}
       \Delta(\lambda)>0\quad(0\le\lambda<h),\qquad
                           P_{\rm rel}(a_-)<P_0 .
\end{equation}

At $\lambda=0$ the first test gives
$P_{\rm rel}(0)=P_0-\Delta(0)<P_0$. By convexity of
$P_{\rm rel}$ on $[a_-,0]$ it suffices to check the other
endpoint. In Proposition~\ref{prop:gap} we use these comparisons
to bound $P$ strictly below $P_0$ outside any fixed neighborhood
of $(0,\Gamma)$. This requires uniform control of the time near
the equilibrium, where $g_a$ is singular.

\subsection{Critical periods near the transitory cycle}
For the local comparison we need the rate at which the time
densities on $M$ and $L$ approach each other. We divide their
difference by the horizontal distance between the branches.
Suppose this quotient has finite order $n\ge0$ at the upper
fold. Thus for $D\downarrow0$ and some $B\ne0$,
\begin{equation}\label{eq:finite}
 \frac{g(M(h-D))-g(L(h-D))}{M(h-D)-L(h-D)}
       = B D^n+O(D^{n+1}).
\end{equation}
The quotient is smooth up to $D=0$. Indeed, in the local coordinate
\begin{equation*}\tag{1.8a}\label{eq:signed}
             \zeta(x)=\sgn(x-\ell)\sqrt{2(h-F(x))}
\end{equation*}
the roots $M(h-D),L(h-D)$ correspond to $+\sqrt{2D},-\sqrt{2D}$,
respectively, so the quotient is smooth and even in $\sqrt D$.
Taylor expansion with derivatives to arbitrary order gives
smoothness in $D$. Under \eqref{eq:gaps} we have $B>0$, since
$B<0$ would give $\Delta(\lambda)<0$ just below $h$.

If $F,\psi$ are real analytic on a neighborhood of $[L(0),0]$,
then \eqref{eq:finite} holds automatically. Indeed, if all
derivatives vanished, the analytic quotient would vanish
identically near zero. The identity
$\psi(x)=\psi(L(F(x)))$ would hold for $x$ just to the right
of $\ell$, hence on $(\ell,0)$ by analytic continuation.
This is impossible since $\psi(0)=0$ and $\psi(L(0))<0$.

We call a pair $(a,\calO)$ critical if $T$ is stationary there
along the curve of pairs at fixed $\eps$. We count critical
periods at their respective pairs, with multiplicity given by
the order of vanishing of $dT/d\xi$ in a regular coordinate $\xi$
on the curve. For the period expansion recall $\delta=\eps^{1/3}$
and set
\begin{equation}\label{eq:coeff}
 G=g'(\ell),\quad \Lambda=g(\ell)-g(r)>0,\quad
 K_f=2\bigl(F'''(\ell)/3-\psi'(\ell)\bigr).
\end{equation}
Let $\alpha_1$ be the largest zero of the Airy function $\Ai$
and $b_*=-2^{1/3}\alpha_1$. We first give the local bound and
sufficient conditions for the highest peak to be global.

\begin{theorem}\label{th:main}
For \eqref{eq:system} assume \textup{(H1)}, \textup{(H2)},
\eqref{eq:normal} and \eqref{eq:finite} with $B>0$. In a fixed
neighborhood of $(0,\Gamma)$, for every sufficiently small $\eps>0$,
all pairs lie on a single smooth curve. In this neighborhood
$T$ has at most three critical periods counted with multiplicities
and at most two local maxima. Each local maximum occurs on a
hyperbolic cycle and satisfies $T_a=0$, $T_{aa}<0$ on its
continuation.
Exactly one pair in the neighborhood attains the largest period
there. Under \eqref{eq:gaps} this pair uniquely maximizes $T$
among all periodic orbits for $a\in I$.

All the critical pairs in the neighborhood converge to $(0,\Gamma)$
as $\eps\downarrow0$. At each of them
\begin{equation}\label{eq:time}
 T=\frac{P_0}{\eps}+\frac{\Lambda b_*}{\delta}
            +(\Lambda K_f-G)\log(1/\delta)+O(1).
\end{equation}
If $n=0$ there is just one critical period there, and at its cycle
\begin{equation}\label{eq:excursion}
                (\ell-\min x)^3\sim\eps\log(1/\eps).
\end{equation}
\end{theorem}

By the \emph{local assumptions} of Theorem~\ref{th:main} we mean
\textup{(H1)} and \textup{(H2)} in full, \eqref{eq:normal}
and \eqref{eq:finite} with $B>0$. In particular we retain the
conditions at infinity and on the whole interval $I$. We omit
only the two comparisons in \eqref{eq:gaps}.

For van der Pol we have $n=0$ and $B=G=1$. More generally,
$\psi'>0$ on $[L(0),0]$ implies $n=0$, $B=G>0$ and the
first inequality in \eqref{eq:gaps}. The second then holds on
a sufficiently small interval $I$ by continuity. To obtain
two peaks we keep the van der Pol cubic and choose the restoring
force so that $n=4$. The parameter $b$ specifying this force
stays fixed as the bias $a$ varies.

\begin{theorem}\label{th:examples}
For $F(x)=x^2/2+x^3/3$ there is a family of polynomials
$\psi_b$ of degree $13$, $3\le b\le4$, with the following property.
For each fixed $b$ one can choose a compact bias interval
$I=I_b$ with zero in its interior, independent of $\eps$, on
which the hypotheses of Theorem~\ref{th:main} hold, including
\eqref{eq:gaps}.
For this choice and every sufficiently small $\eps>0$ there
are exactly two local period maxima near $(0,\Gamma)$. The
cycles at and between the maxima repel, and the bias $a$ is a
regular coordinate there.

The cycles at both peaks cross $x=\ell$ to the left. Measured by
$d=h-y$ at this crossing, the smaller depth has order
$(\eps\log(1/\eps))^{2/3}$ and the larger is asymptotic to
$\sqrt{b\eps}$. The unique global maximizer on $I$ is the
shallower cycle for $3\le b<11/3$ and the deeper one for
$11/3\le b\le4$.
\end{theorem}

\subsection{The limit at the jump and the van der Pol maximum}
The cycles at both peaks in Theorem~\ref{th:examples} have the
same limit even after magnification at the jump. To state this precisely
we use the blow-up of $(\ell,h,0)$ in $(x,y,\eps)$ with
weights $(1,2,3)$. A lift records the radius $\rho_0\ge0$ and
direction in
\begin{equation}\label{eq:rays}
 (x-\ell,y-h,\eps)=(\rho_0\bar x,\rho_0^2\bar y,\rho_0^3\bar\eps),
 \quad \bar x^2+\bar y^2+\bar\eps^2=1,\quad \bar\eps\ge0
\end{equation}
with each direction retained at $\rho_0=0$. These directions
form the exceptional hemisphere. The ratios
$X=(x-\ell)/\delta$, $v=(y-h)/\delta^2$ give its interior
coordinates. Below $h$ use $\chi=(x-\ell)/\sqrt{h-y}$ and
$E=\eps/(h-y)^{3/2}$, with $E=0$ on the equator.
Figure~\ref{fig:geometry}(b) shows the stereographic projection
$(\bar x,\bar y)/(1+\bar\eps)$. At the leftward crossing
$E=\eps/d^{3/2}$ tends to zero at either peak.

\begin{theorem}\label{th:lift}
Under the local assumptions of Theorem~\ref{th:main}, the lifts
of all the critical cycles there have the same Hausdorff limit.
It consists of the lift of \eqref{eq:Gamma} away from the jump
point and two closed arcs over that point. The first runs along
the equator from $\chi=\sqrt2$ to $-\sqrt2$. The second is the
closure of the solution of $dX/dv=v+X^2/2$ that tracks the
attracting branch as $v\to-\infty$,
\begin{equation}\label{eq:airy}
 X_*(v)=2^{2/3}\frac{\Ai'(-2^{-1/3}v)}{\Ai(-2^{-1/3}v)},
            \qquad -\infty<v<b_* .
\end{equation}
\end{theorem}

For comparison, the dashed curve in Figure~\ref{fig:geometry}(b)
uses $\Bi$ in place of $\Ai$ in \eqref{eq:airy} up to its own
first pole. The large positive argument asymptotics and first
negative zero of $\Bi$ give the endpoints $\chi=\sqrt2$ and
the positive horizontal direction \cite[\S\S9.7(ii), 9.9(i)]{DLMF}.

For van der Pol the integral tests hold on
$[-1/2,1/2]$ and there are no periodic orbits for $a\ge0$.
We thus obtain a result on the entire half-line in
\cite[(1.7)]{DD}.

\begin{corollary}\label{cor:vdp}
Let $F(x)=x^2/2+x^3/3$, $\psi(x)=x$, $a\ge-1/2$.
For every sufficiently small $\eps>0$ the pair maximizing $T$
is unique. Its cycle is hyperbolic and attracting, and $T_{aa}<0$
at the maximum. The leftward excursion satisfies
\eqref{eq:excursion}. As $\eps\downarrow0$ the lifted cycles
converge in Hausdorff distance to the set in Theorem~\ref{th:lift},
including both arcs over the jump, with $\ell=-1$, $h=1/6$,
$r=1/2$.
The maximizing bias and period satisfy
\[
 a_*=-\eps-12\eps^2+O(\eps^3),\qquad
 T_{\max}=\frac9{8\eps}+3 b_*\eps^{-1/3}-\log(1/\eps)+O(1).
\]
\end{corollary}

\noindent\textbf{Counting cycles and counting critical periods.}
De Maesschalck, Dumortier and Roussarie
\cite[(1), Fig.~1 and Theorem~1]{DMR} consider $\dot y=\eps(a-x)$
and count nearby periodic orbits at fixed parameters. In their
case~I (Hopf), the critical curve is cubic in shape and the
passage from the attracting to the repelling arc occurs at the
lower fold, with the bias within $O(\eps)$ of its abscissa.
For sufficiently small $\eps>0$ they give an upper bound of
one orbit near the transitory cycle if the slow divergence
integral is nonzero and two if it vanishes.
For the same slow equation and
any fixed quintic $F$, Chen, Chen and Xiao \cite[Theorem~1.1]{CCX} obtain
a global bound of two limit cycles for small $\eps>0$ and
small $|a|$. They count multiplicity as the order of a zero of
the Poincar\'e displacement function.

Each of these bounds concerns intersections with a slice
$a=\mathrm{const}$. We count stationary points of the period along
the curve of pairs. In Theorem~\ref{th:examples},
$a$ is a regular coordinate even across the two maxima of $T$.
At a center one can instead vary the orbit within a period
annulus of a fixed vector field. For example, Huzak and Rojas
\cite[Theorem~1.1]{HR} study the period as a function of
section height near a planar turning point.

\section{Excluding longer cycles away from the transition}\label{sec:global}

The inequalities in \eqref{eq:gaps} compare singular paths.
To deduce a uniform gap for small positive $\eps$, we must
control both the limiting orbits and the time spent near the
equilibrium. We can do this before constructing any canards.

\begin{proposition}\label{prop:gap}
Assume \textup{(H1)}, \textup{(H2)} and \eqref{eq:gaps}.
For every neighborhood $U$ of $(0,\Gamma)$ there is a
$\nu>0$ such that $P\le P_0-\nu$ for all pairs outside $U$
with $a\in I$ and $\eps$ sufficiently small.
\end{proposition}

\subsection{Confinement and the turns of both coordinates}
We show that all cycles lie in a fixed compact rectangle.
Write $b=x_a$. By compactness of $I$ we can take $K$ so large
that for $|x|\ge K$ both $F(x)$ and $\psi(x)-a$ have the sign
of $x$ and $|F(x)|\ge1$, uniformly in $a$. Choose a smooth bounded
nondecreasing function $U_1$ with $U_1'=1$ on $[-K,K]$ and
$U_1'=0$ outside $[-K-1,K+1]$. For
\[
 V=\eps\int_b^x (\psi(t)-a)\dd t+y^2/2-\eps U_1(x)y
\]
we have
\[
 \dot V/\eps=q_a(x)(F(x)-\eps U_1(x))+U_1'(x)y(F(x)-y).
\]
For small $\eps$ this derivative is negative outside a fixed
rectangle. Indeed, it is negative for $|x|\ge K+1$. For
$|y|$ large it is also negative on the two transition intervals
and on $[-K,K]$. On each cycle $V$ therefore attains its maximum
inside the rectangle, where it is uniformly bounded. Since the
integral in $V$ is nonnegative and $U_1$ is bounded, we obtain
a uniform bound on $|y|$. At the extreme abscissas $y=F(x)$,
so $|x|$ is bounded as well.

In this rectangle write $q_a(x)=(b-x)D_a(x)$ with
$0<c\le D_a\le C$, using the simple zero hypothesis. In coordinates
$u=x-b$, $z=y-F(x)$ we have
\begin{equation}\label{eq:velocity}
 \dot u=z,\qquad \dot z=-\eps uD_a(x)-F'(x)z.
\end{equation}
Both $u$ and $z$ change sign by periodicity. By \eqref{eq:velocity}
all crossings of a given coordinate half-axis are transverse
and have the same orientation. Since the orbit is a simple
closed curve, each half-axis is crossed exactly once.
Write $m_-,m_+$ for the extreme abscissas and
$Y_-,Y_+$ for the extreme heights. There are two graphs
$x_-(y)<b<x_+(y)$ on $(Y_-,Y_+)$, traversed upwards on the left
and downwards on the right. They turn at $F(m_-),F(m_+)$,
respectively, and $Y_-<F(b)<Y_+$.

Consider a sequence of cycles with $\eps\to0$ and $b\to b_0$.
If $b_0>0$, then $F'\ge c>0$ on the part $x\ge b$.
For large $C$, \eqref{eq:velocity} gives $\dot z>0$ at
$z=-C\eps$ there. Thus $z\ge-C\eps$ from $m_+$ down to $b$
and $Y_-\ge F(b)-C\eps$. Fix $\sigma>0$ small. For small
$\eps$ we have $F(b-\sigma)<Y_-$, so that $\dot x>0$ at
any intersection with $x=b-\sigma$. The cycle would lie in
$x>b-\sigma$, where the divergence $-F'$ is strictly negative.
This contradiction leaves $b_0\in(\ell,0]$.

For small $\eps$ along this sequence we have
\begin{equation}\label{eq:turns}
 m_-<0<m_+,\qquad Y_-<0,\qquad Y_-\to0,\qquad Y_+\le h+o(1).
\end{equation}
Indeed, a cycle confined to $x\ge0$ or to $[\ell,0]$ in $x$
is excluded by the divergence. If $b<0$ and $m_-<\ell$, the
rightward crossing of $\ell$ has $y>h$. Then $Y_+>h$, whereas
$\max_{[b,0]}F=F(b)$ stays strictly below $h$. The orbit from
$(b,Y_+)$ crosses $0$ in bounded fast time. These observations
give the first inequality, and $y<0$ at the leftward crossing
of $0$. On $x\ge b$ we have $F\ge0$ and on $x\le b$ we have
$F\le h$. Below $-\sigma$ on the right or above $h+\sigma$
on the left the horizontal speed has modulus at least $\sigma$,
so the additional height change is at most $C\eps/\sigma$.
This proves \eqref{eq:turns}.

\subsection{Slow time in a strip about the equilibrium}
The graphs alone need not control the integral of $|g_a|$ close
to $x=b$. We estimate this part in the original time using
\eqref{eq:velocity}.

\begin{lemma}\label{lem:strip}
Along every sequence as in \eqref{eq:turns}, uniformly for
$0<\sigma<1$,
\[
                  \int_{|x-b|\le\sigma}\eps\dd t
                       \le C(\sigma+\sqrt\eps).
\]
\end{lemma}

\begin{proof}
The angle $\theta=\arg(\sqrt\eps\,u+iz)$ satisfies
\[
 \dot\theta=-\sqrt\eps\,
  \frac{z^2+\eps D_a u^2+F'u z}{z^2+\eps u^2}.
\]
Since $D_a$ is bounded below by a positive constant, we have
\[
 c\eps\le -\sqrt\eps\,\dot\theta+
        \frac{\eps |F'u z|}{z^2+\eps u^2}.
\]
On any subarc of a quadrant the net angular change has modulus
at most $\pi/2$. Integrating and using $|z|\dd t=|dx|$, we
bound the slow time on this subarc by
\[
 C\sqrt\eps+C\int\frac{|F'(x)|}{|u|}\,|dx|.
\]
For $|u|\ge c_0|b|$ the ratio is bounded by $C_{c_0}$ since
$F'(0)=0$. There is just one arc in each quadrant and $x$ is
monotone on it. Hence the part of the strip with
$|u|\ge c_0|b|$ costs $O(\sigma+\sqrt\eps)$ for any fixed
$0<c_0<1$.

It remains to bound the time for $|u|\le c_0|b|$.
Fix a small $k>0$. If $|b|\le k\sqrt\eps$, then for
$|u|\le k\sqrt\eps$ we have $|F'u z|\le Ck(z^2+\eps u^2)$.
Thus $\dot\theta\le-c\sqrt\eps$, and the slow time in this
region is $O(\sqrt\eps)$.

Suppose $B_0=|b|>k\sqrt\eps$. On $|u|\le 2c_1 B_0$ for small
$0<c_1<1/2$, $F'$ has the sign of $b$, $|F'|\ge c B_0$ and
$F\ge c B_0^2$ since $b$ stays away from $\ell$. On either
arc of fixed sign of $z$,
\begin{equation}\label{eq:energy}
             \frac{d(z^2)}{du}=-2 F'z-2\eps u D_a .
\end{equation}
On the leftward arc the height is minimal at $x=b$ and
negative at $x=0$, hence negative between these two points.
Since $x=0$ corresponds to $u=-b$, we have $y<0$ and hence
$|z|\ge c B_0^2$ from $u=0$ to $u=-2c_1b$. In the other
direction, from $u=0$ towards $2c_1 b$, the term $-2F'z$
in \eqref{eq:energy} contributes
nonnegatively to the change in $z^2$. The possible loss is
at most $C\eps c_1^2 B_0^2\le C(c_1/k)^2 B_0^4$. Choosing
$c_1$ small in terms of $k$, we reach $2c_1 b$ with
$|z|\ge c' B_0^2$ throughout.

The two arcs have the same extreme abscissas, so the rightward
arc also crosses $|u|\le2c_1B_0$. Here $z>0$ and
$dz/du=-F'-\eps uD_a/z$. From $u=2c_1 b$ towards zero,
$u$ and $F'$ have the same sign until $u=0$. Thus $z$ increases
by at least $c B_0$ per unit distance. In particular $z\ge c c_1 B_0^2$
from $u=c_1 b$ to zero. From zero towards $-c_0 b$, the first
term of \eqref{eq:energy} again contributes nonnegatively.
Taking $0<c_0<c_1$ small enough in terms of $c_1$ and $k$, we retain
$z\ge c' B_0^2$. Since $|dx|=|z|\dd t$, the two crossings of
$|u|\le c_0 B_0$ cost $O(\eps/B_0)=O(\sqrt\eps)$ in slow time.
\end{proof}

\subsection{The limiting periods}
We can now pass to the limit on each height graph and compare
the resulting times, without prescribing which periodic orbits
persist at a given bias.

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
Suppose there are pairs outside $U$ with $\eps\to0$ and
$\liminf P\ge P_0$. Passing to a subsequence, we may assume
$a\to a^0$, $b\to b_0$, $m_-\to m$, $m_+\to r_1$ and
$Y_+\to Y$. By \eqref{eq:turns}, $0\le Y\le h$. Each graph satisfies
\[
 \int_{Y_-}^{Y_+}|y-F(x_\pm(y))|\dd y
                =\eps\int_{\rm arc}|q_a(x)|\,|dx|=O(\eps).
\]
Each graph is monotone on either side of its turn. Selecting
limits on a countable dense set on each limiting interval of
monotonicity gives convergence at every continuity point of
the limiting graph. Along this subsequence, the integral bound
implies $F(x_\pm(y))\to y$ almost everywhere on $(0,Y)$.
Convergence of the graphs is uniform on compact subintervals
away from the turns where the limit is continuous. We also have
\begin{equation}\label{eq:upperheight}
                   Y\le\max\{F(b_0),F(r_1)\}.
\end{equation}
Otherwise $y-F(x)$ would stay uniformly positive from $(b,Y_+)$
past $m_+$ since $F$ has no interior maximum on $[b,m_+]$
and the change of $y$ in bounded fast time is $O(\eps)$.

\textbf{Case 1.} Suppose $b_0<0$. Then $Y\ge F(b_0)>0$.
If $F(m)>0$, the left graph would decrease with height just
above zero. Yet the only possible root to the left of $b_0$
there is $L$, which increases. Since $F(m)\ge0$, we have
$F(m)=0$ and $m=L(0)$. The rightward crossing of $\ell$ gives
$Y=h$, hence $r_1=r$ by \eqref{eq:upperheight}. Both graphs
increase with height between their limiting turns. This
excludes $M$ almost everywhere, leaving $L$ and $R$.

\textbf{Case 2.} Suppose $b_0=0$. Then $a^0=0$ and $F(r_1)=Y$
by \eqref{eq:upperheight}. Put $\lambda=F(m)$. If $m\ge\ell$
then $\max_{[m_-,b]}F\to\lambda$. As in \eqref{eq:turns}, any
fixed excess above this maximum can be followed by only $O(\eps)$
further rise. Hence $Y=\lambda$. If $m<\ell$ then $Y=h$ by
the crossing of $\ell$. The right graph tends to $R$. The left
graph tends to $M$ below $\lambda$ and to $L$ above $\lambda$,
since it decreases and then increases with height.

On each graph we integrate $|g_a(x)|\dd y$ with increasing
limits. With a continuous cutoff vanishing for $|x-b|\le\sigma$
and equal to one for $|x-b|\ge2\sigma$, bounded convergence
applies. By Lemma~\ref{lem:strip} the omitted slow time has
limsup $O(\sigma)$. Letting $\sigma\downarrow0$, we obtain
\begin{equation}\label{eq:limits}
 \lim P=
 \begin{cases}
 P_{\rm rel}(a^0),&b_0<0,\\
 \displaystyle\int_0^\lambda(g(M(y))-g(R(y)))\dd y,
                    &b_0=0,\quad m\ge\ell,\\
 P_0-\Delta(\lambda),&b_0=0,\quad m<\ell .
 \end{cases}
\end{equation}
This includes $Y=0$. The integrand in \eqref{eq:rel} is a sum
of reciprocals of positive affine functions of $a$, hence convex.
The possible singularity at $a=0$ is bounded by $C/\sqrt y$.
By continuity and convexity, $P_{\rm rel}$ is bounded by its
larger endpoint value. Both are below $P_0$ by \eqref{eq:gaps}
and $P_{\rm rel}(0)=P_0-\Delta(0)$.

The integrand in the second case of \eqref{eq:limits} is
positive. In the third case $\lambda<h$. By \eqref{eq:gaps}
a limit at least $P_0$ therefore requires $a^0=0$, $m=\ell$
and $Y=h$. Both turns then tend in height to $h$ and the
rightward arc between them covers the limiting interval $[\ell,r]$.
Near zero height both graphs stay close to $0$ by monotonicity
and $b\to0$. Together with uniform convergence on compact
interior intervals this gives Hausdorff convergence to $\Gamma$.
Since $a^0=0$, the pairs eventually belong to $U$, a contradiction.
\end{proof}

\section{Closing a trajectory prescribed at the upper fold}\label{sec:close}

By Proposition~\ref{prop:gap}, the global comparison reduces
to a neighborhood of $(0,\Gamma)$. For the construction in
this neighborhood we use only the local assumptions of
Theorem~\ref{th:main}. Since the bias can vary exponentially
little across a family of canards, we prescribe a point near
the upper fold and solve for the bias by matching the two
ends of the trajectory at $x=0$.

\subsection{Return from the jump}
Take a small fixed $\rho>0$ and put $x_e=\ell+\rho$. Choose
$\eta>0$ small compared with $\rho^2$, and put $y_0=h-\eta$,
so $F(x_e)<y_0$. Let $e$ be the height at $x_e$ on the rightward
passage. For $|e-h|\le\eta/2$ and $a$ close to zero write
$(j,y_0)$ for the subsequent intersection near $R(y_0)$.
For any smooth weight $\omega(x)$ let $\calR_\omega(e,a)$ be
$\int\eps\omega(x)\dd t$ from $(x_e,e)$ to $(j,y_0)$ and set
$\calR=\calR_1$. We will also need $\omega=F'$ for the
stability calculation.

We record the scalar estimates that justify differentiating the
passage times. On a fixed bounded $z$-interval consider
$\eps x_z=H(x,z,\lambda)$ with a smooth root $U(z,\lambda)$
and $H_x\le-c<0$ on a tube about the root. The auxiliary parameters
$\lambda$ range in a compact set with uniformly smooth coefficients.
For initial data in a smaller tube at $z=0$ we have
\begin{align}
 x-U&=O(\eps+e^{-cz/\eps}), \label{eq:tube}\\
 x&=U+\eps U_z/H_x(U,z,\lambda)+O(\eps^2)
                                          \quad (z\ge z_1>0).
 \label{eq:tube2}
\end{align}
For \eqref{eq:tube} we integrate the equation for $x-U$.
The secant slope of $H$ between $U$ and $x$ is at most $-c$,
so the solution stays in the tube for small $\eps$. For
\eqref{eq:tube2} we use the same estimate with the approximation
$U+\eps U_z/H_x(U,z,\lambda)$, whose residual before division
by $\eps$ is $O(\eps^2)$.

For uniformly smooth data both estimates hold with any fixed
number of $\lambda$ derivatives, after reducing $c$. Put
$U_0=U$ and $U_1=U+\eps U_z/H_x(U,z,\lambda)$.
For $m=0,1$ set $E=x-U_m$ and
$r_m=\eps\partial_z U_m-H(U_m,z,\lambda)$. Then
\[
 \eps E_z=H(U_m+E,z,\lambda)-H(U_m,z,\lambda)-r_m .
\]
At fixed $E$ the pure $\lambda$ derivatives of the right side
are $O(|E|+\eps^{m+1})$. On differentiating along the solution,
the highest derivative of $E$ has coefficient $H_x(x,z,\lambda)$.
All products of lower derivatives are controlled by induction.
Integration against $\eps^{-1}e^{-c(z-u)/\eps}$ gives the
claimed estimates.

Away from the initial end \eqref{eq:tube2} also holds with any
fixed number of $z$ derivatives. Indeed one can first cancel
further powers of $\eps$. If $r_m=\eps^{m+1}r+O(\eps^{m+2})$,
we add $\eps^{m+1}r/H_x(U,z,\lambda)$ to $U_m$. Each subsequent
$z$ derivative of the error costs at most one power of $\eps$
by the equation.

For polynomially bounded data derivatives the same reasoning
gives polynomial bounds. The derivative in the initial value
alone is $\exp(\eps^{-1}\int_0^z H_x\dd u)$, exponentially small
for $z\ge z_1$, as are its fixed-order derivatives. These
conclusions apply at a transverse terminal section by implicit
differentiation if the crossing speed in $z$ is bounded away
from zero and the section is independent of the initial value.

We obtain, with $R$ continued slightly above $h$,
\begin{equation}\label{eq:return}
 \calR_\omega(e,a)=-\int_{y_0}^e\omega(R(y))g_a(R(y))\dd y
                    +O_{C^3(e,a)}(\eps),\qquad j=R(y_0)+O(\eps).
\end{equation}
To see this, we first choose $x_b<r$ close to $r$ and then
take $\eta$ sufficiently small. From $x_e$ to $x_b$ the
velocity $y-F(x)$ is bounded below by a positive constant.
Integrating in $x$ gives an arrival height $e_b=e+O_{C^3}(\eps)$
and a slow time $O_{C^3}(\eps)$. For $z=e_b-y$ we obtain
\[
        \eps x_z=(F(x)-y)/q_a(x).
\]
It satisfies \eqref{eq:tube} with $U=R(e_b-z)$. Replacing
$-\omega(x)g_a(x)$ by its value on $U$ in the integral up to
$e_b-y_0$ costs $O_{C^3}(\eps)$ by \eqref{eq:tube}--\eqref{eq:tube2},
including the moving endpoint. On a final fixed interval in $y$,
$e$ occurs only in the initial data. Thus all derivatives of $j$
through order three involving $e$ are exponentially small.

\subsection{Matching across the lower fold}
An upper arc is a trajectory of \eqref{eq:system} from $(i,y_0)$
near $M(y_0)$ to $(j,y_0)$ near $R(y_0)$, with $y>y_0$
between the two endpoints. Suppose such arcs depend on
a section coordinate $\xi$ and the bias $a$. Their contribution
to $P$ is denoted by $\mathcal T(\xi,a)$. On the central part
of the lower arc $x$ decreases and we use
\begin{equation}\label{eq:p}
 p=(F(x)-y)/\eps,\qquad
 \eps p'=F'(x)+\frac{a-\psi(x)}p,\qquad
 p_0(x)=\frac{\psi(x)}{F'(x)} .
\end{equation}
Here $p_0$ is smooth and positive on $(\ell,r]$, with
$p_0(0)=\psi'(0)/F''(0)$. In this coordinate slow time is
$-dx/p$. The next lemma separates the dependence of the period
on the upper arc from the choice of $a$.

\begin{lemma}\label{lem:match}
Fix $K$ sufficiently large. Suppose for $|a|\le K\eps$ that
$i,j,\mathcal T$ are smooth with polynomial bounds through three
derivatives in $(\xi,a)$, and all derivatives of $i,j$ involving
$\xi$ through this order are exponentially small. Assume $i,j$
belong to sufficiently small fixed neighborhoods of $M(y_0),R(y_0)$,
respectively. Each label $\xi$ gives a unique closing bias $a(\xi)$
in this range. Its first three derivatives are exponentially small.
For each fixed $N\ge1$ we have, uniformly in the labels,
\begin{equation}\label{eq:formal}
 a(\xi)=\bar a_N(\eps)+O(\eps^{N+1}),\qquad
 \bar a_N(\eps)=\sum_{j=1}^N a_j\eps^j .
\end{equation}
The coefficients are determined by
\begin{equation}\label{eq:aj}
 a_j=\sum_{i+k=j-1}p_i(0)p_k'(0),\qquad
 p_j=\frac{\sum_{i+k=j-1}p_i p_k'-a_j}{F'}\qquad (j\ge1)
\end{equation}
near zero, with indices $i,k\ge0$. The lower arc contributes
\begin{equation}\label{eq:lower}
 \int_{\rm lower}\eps\omega(x)\dd t
      =\int_{M(y_0)}^{R(y_0)}\frac{\omega(x)}{p_0(x)}\dd x+O(\eps)
\end{equation}
with exponentially small first three total $\xi$ derivatives.
In particular, along the closed family,
\[
 \frac{d^jP}{d\xi^j}=(\partial_\xi^j\mathcal T)(\xi,a(\xi))
                     +O(e^{-c/\eps}),\qquad 1\le j\le3 .
\]
Every sequence of cycles tending to $(0,\Gamma)$ eventually
has $|a|<K\eps$.
\end{lemma}

\begin{proof}
For each prescribed upper arc we transport its two endpoints
to a fixed interval about zero. There we solve the matching
equation and compute the common expansion of the bias. Finally
we show why every sequence approaching $(0,\Gamma)$ must
eventually satisfy $|a|<K\eps$. Lemma~\ref{lem:charts} will
supply the sections that cover these sequences.

\textbf{Step 1. Transport on the regular branches.}
Fix $c>0$ small with $M(y_0)<-c<0<c<R(y_0)$. We integrate
backwards from $(i,y_0)$ and forwards from $(j,y_0)$, using
$z=y_0-y$ in both cases. The equation
$\eps x_z=(F(x)-y)/q_a(x)$ is contracting down to and slightly
past the respective sections $x=-c,c$. There
$x_z=-1/F'(x)+O(\eps)$, and by \eqref{eq:tube2}
\begin{equation}\label{eq:pc}
                 p(\pm c)=-q_a(\pm c)/F'(\pm c)+O(\eps).
\end{equation}
This holds for arbitrary $a\to0$. The section data and the
integrals on the regular pieces have polynomial derivative
bounds, with exponentially small derivatives involving $\xi$.
For $|a|\le K\eps$, integration of \eqref{eq:tube} gives their
portions of \eqref{eq:lower}, since on a root of $F(x)=y$ one
has $g(x)\dd y=-dx/p_0(x)$.

\textbf{Step 2. Existence and uniqueness.}
With the data from Step~1, let $p_L$ solve \eqref{eq:p} from
$-c$ to zero and $p_R$ from $c$ to zero. On $p_0/2\le p\le2p_0$,
\[
 \eps(p-p_0)'=\frac{\psi(x)-a}{pp_0}(p-p_0)
                       +\frac a{p_0}-\eps p_0' .
\]
Since $\psi(x)/x$ is positive near zero and $a=O(\eps)$, the
propagator from $t$ to $x$ on either half, $|t|\ge|x|$, is bounded
by $C\exp[-c_1(t^2-x^2)/\eps]$. Its integral in $t$ is bounded
by $C\eps/(|x|+\sqrt\eps)$, by using both
$t^2-x^2\ge(t-x)^2$ and $t^2-x^2\ge |x||t-x|$.
Consequently
\begin{equation}\label{eq:gauss}
 |p-p_0|\le C |p(\pm c)-p_0(\pm c)|e^{-c_1(c^2-x^2)/\eps}
                        +\frac{C\eps}{|x|+\sqrt\eps}.
\end{equation}
For endpoint errors $o(1)$ the right side is uniformly $o(1)$.
Since $\min_{[-c,c]}p_0>0$, both solutions continue to zero.

Put $\Phi=p_L(0)-p_R(0)$ and fix $K>1+\max_{[-c,c]}|p_0p_0'|$.
At $a=\pm K\eps$ the forcing $a/p_0-\eps p_0'$ has the sign
of $a$ and modulus at least $c_2\eps$. On $|t|\le\sqrt\eps$
the propagator to zero is bounded below by a positive constant.
The two integrations have opposite orientations, so the two
forcing integrals add in $\Phi$. Their combined magnitude is
at least a constant times $\sqrt\eps$, whereas the endpoint
terms are exponentially small. Thus $\Phi$ has the sign of $a$
at both ends of the bias interval.

In the equation for $\partial_a p$ the coefficient is
$(\psi-a)/(\eps p^2)$ and the forcing is $1/(\eps p)$. The
same propagator estimates give
\begin{equation}\label{eq:phia}
                 c_3/\sqrt\eps\le\Phi_a\le C/\sqrt\eps ,
\end{equation}
since the endpoint derivatives contribute only exponentially
small terms. Hence there is a unique smooth match. Successive
differentiation gives polynomial bounds through order three
for $p_L,p_R$ and the integrals of $\omega/p$ on the two halves.
Derivatives involving $\xi$ are exponentially small because
$\xi$ enters only through the endpoint data. By implicit
differentiation and \eqref{eq:phia} the first three derivatives
of $a(\xi)$ are also exponentially small. The chain rule now gives
exponentially small total derivatives of the lower integral.
In the first three total derivatives of $\mathcal T(\xi,a(\xi))$
every term involving a derivative of $a$ is likewise
exponentially small.

The matched curve lies below $y_0$ on its lower part, with
$\dot x<0$ on $[-c,c]$. There is just one upward crossing of
$y_0$, so its traversal time is the least period. Conversely,
both halves reach the ray $x=0$, $y<0$, on which every crossing
has $\dot x<0$. As a simple closed orbit can intersect this
ray at most once, closure requires $\Phi=0$.

\textbf{Step 3. The common coefficients.}
Put $\widehat p_N=\sum_{j=0}^N\eps^j p_j$. With the choice
\eqref{eq:aj} all coefficients through order $N$ vanish in
\[
          F'\widehat p_N+\bar a_N-\psi
                      -\eps\widehat p_N\widehat p_N'.
\]
Each numerator in \eqref{eq:aj} vanishes at the simple zero
of $F'$, so the division is smooth. For a matched orbit,
the equation for $p-\widehat p_N$ has coefficient
$(\psi-a)/(p\widehat p_N)$ and forcing
$(a-\bar a_N)/\widehat p_N+O(\eps^{N+1})$ before division
by $\eps$. Thus the same propagator bounds as in
\eqref{eq:gauss} apply. Write $K_N(t)$ for the positive
propagator from $t$ to zero on each half.
The two values of $p-\widehat p_N$ at zero agree. Subtracting
the two integral formulas and multiplying by $\eps$ gives
\[
 (a-\bar a_N)\int_{-c}^c\frac{K_N(t)}{\widehat p_N(t)}\dd t
   =O\left(\eps^{N+1}\int_{-c}^c K_N(t)\dd t\right)+O(e^{-c'/\eps}).
\]
Both integrals are comparable to $\sqrt\eps$, proving
\eqref{eq:formal}. For $N=1$ the forcing is thus $O(\eps^2)$.
Applying the propagator estimate of Step~2 to
$p-\widehat p_1$ gives, on either half,
\[
 |p-\widehat p_1|\le C|p(\pm c)-\widehat p_1(\pm c)|
 e^{-c_1(c^2-x^2)/\eps}+\frac{C\eps^2}{|x|+\sqrt\eps}.
\]
By \eqref{eq:pc} the endpoint errors are $O(\eps)$.
Since $\widehat p_1=p_0+\eps p_1$, we obtain
$p=p_0+O(\eps)$ on $[-c,c]$, proving \eqref{eq:lower}.

\textbf{Step 4. Necessity of the bias range.}
For a sequence tending to $(0,\Gamma)$ the two extreme
abscissas tend to $\ell,r$, and both turn heights tend to $h$.
The rightward crossing of $x_e$ has $e\to h$ since $y$ first
increases and then decreases between the turns and $Y_+\to h$
by \eqref{eq:turns}. The intersections at $y_0$ approach
$M(y_0),R(y_0)$ and the central part of the leftward arc has
$p>0$. We now hold the actual endpoint data \eqref{eq:pc}
fixed at $\pm c$. The signs at $\pm K\eps$ in Step~2 still
hold for these $o(1)$ endpoint errors. For $p>0$ the right
side of \eqref{eq:p} increases with $a$. If $a>K\eps$,
comparison from $-c$ gives a larger $p_L(0)$ than at $K\eps$,
while comparison from $c$ gives a smaller $p_R(0)$. Hence
$\Phi>0$. For $a<-K\eps$ we obtain $\Phi<0$. Neither case
allows a match.
\end{proof}

\section{Passage through the upper fold}\label{sec:pass}

To construct the upper arcs in Lemma~\ref{lem:match} we use
three overlapping sections. On the portions parametrized by
the exit height at $x_e$ or by the position at $y=h$, the
period increases with exit height. To locate the critical
points we need a third coordinate, the depth of the leftward
crossing of $x=\ell$. This depth also determines the limiting
geometry at the jump.

\subsection{From fold height to the right branch}
In the box $|x-\ell|\le\rho$, $|y-h|\le\eta$ we have $q_a>0$
for $|a|\le K\eps$. Put
\[
 \sigma_\eta=\eta/\delta^2,\qquad
 \phi(u)=\frac{h-F(\ell+u)}{u^2},\quad\phi(0)=1/2,\qquad
 Q(X)=q_a(\ell+\delta X).
\]
The entrance is at $v=-\sigma_\eta$, the exit at $X=\rho/\delta$.
The equations for $X=(x-\ell)/\delta$, $v=(y-h)/\delta^2$ and
the slow time element are
\begin{equation}\label{eq:inner}
 \frac{dX}{dv}=f(X,v)=\frac{N(X,v)}{Q(X)},\qquad
 N=v+X^2\phi(\delta X),\qquad \eps\dd t=\frac{\delta^2}{Q(X)}\dd v .
\end{equation}
For the cubic in Corollary~\ref{cor:vdp} the numerator is
$v+X^2/2-\delta X^3/3$ and $Q=1+a-\delta X$. Thus $v$ increases
through the jump. In the lower chart of \eqref{eq:rays}, putting
$u=\sqrt{h-y}$, the same cubic gives
\[
 \frac1u\frac{d\chi}{dt}=-1+\chi^2/2-u\chi^3/3+\chi E q_a(x)/2 .
\]
At $u=E=0$ the direction is from $\sqrt2$ to $-\sqrt2$ on
the intervening equatorial arc. This fixes the signs for the
comparison with \cite[(3.4), Fig.~3.3]{DD}.

For the general equation write $\sigma=-v$ below $h$.
Differentiating \eqref{eq:inner}, for $0\le \sigma\le \sigma_\eta$
we have
\begin{equation}\label{eq:convex}
 \tfrac12\le f_{XX}\le2,\qquad
 |f_X(X,-\sigma)-X|\le C\bigl(\delta(\sigma+X^2)+\eps |X|\bigr).
\end{equation}
Here $Q=1+O(\delta |X|+\eps)$ and $Q^{(j)}=O(\delta^j)$ for
$j\ge1$. We take $\rho$, then $\eta$, sufficiently small.

For bounded $z=X(0)$ let $b_\delta(z,a)$ be the value of $v$ at
exit and $\delta^2 U_\delta(z,a)$ the slow time from $v=0$ to
exit. In the limit write $b(z)$ for the first positive pole of
\begin{equation}\label{eq:ric}
                       X'=v+X^2/2,\qquad X(0)=z.
\end{equation}
It is finite since $X'\ge v$ for $v>0$ and $X'\ge X^2/2$
once $X$ becomes positive there. Include the regular return by
defining
\begin{equation}\label{eq:exitgain}
 D_\delta(z,a)=-\partial_z\left(
 U_\delta(z,a)+
 \frac{\calR(h+\delta^2 b_\delta(z,a),a)-\calR(h,a)}{\delta^2}
                              \right).
\end{equation}

\begin{lemma}\label{lem:exit}
On every compact $z$-interval, $b'<0$ and, uniformly in
$|a|\le K\eps$,
\[
 b_\delta\to b,\quad U_\delta\to b\quad\text{in }C^3(z),
 \qquad D_\delta\to-\Lambda b'\quad\text{in }C^2(z).
\]
Mixed derivatives in $(z,a)$ of $b_\delta,U_\delta$ through
order three are bounded.
\end{lemma}

\begin{proof}
Fix $X_1>1$ larger than all the initial values under
consideration. Smooth dependence on compact intervals applies
up to the transverse crossing of $X_1$. Beyond this crossing
we use $X$ as the independent variable. The height $v$ and
the rescaled slow time $U=\delta^{-2}\int\eps\dd t$ satisfy
\begin{equation}\label{eq:inverse}
                 v_X=Q/N,\qquad U_X=1/N .
\end{equation}
Both right sides are $O(X^{-2})$ since $v\ge0$, hence $v$
remains bounded. The same bound holds for their derivatives
in $(v,a)$ through order three. Gronwall's inequality bounds
the variations, so the tails beyond $X_2\ge X_1$ contribute
$O(1/X_2)$ with these derivatives. This holds both up to
$\rho/\delta$ and, in the limit, up to infinity. In the limiting equation
$Q=1$, so $U=v$ and both tend to $b(z)$ as $X\to\infty$.

For $\delta=0$, let $v_1(z)$ be the height at $X_1$.
Implicit differentiation gives
\[
v_1'(z)=-\partial_z X(v_1;z)/X'(v_1;z)<0,
\]
since the initial
variation and the crossing speed are positive. From $X_1$ to
infinity this derivative is multiplied by the exponential of
a finite integral. Hence $b'<0$. Finally, $\calR_e\to-g(r)$
at these exits by \eqref{eq:return}, giving the limit in
\eqref{eq:exitgain}.
\end{proof}

\subsection{The leftward crossing}
For $s>0$ prescribe $X(-s)=0$ and write $X(v;s,a)$ for the
solution of \eqref{eq:inner}, $z_\delta(s,a)=X(0;s,a)$.
We use the coordinate $s$ in the range
\begin{equation}\label{eq:srange}
                1\le s\le \sigma_\eta/4,\qquad d=\delta^2s.
\end{equation}
Thus $d=h-y$ at the crossing. For the solution estimates
we also allow $0\le s<1$. The sensitivity to $s$ is
concentrated near $v=-s$, as follows.

\begin{lemma}\label{lem:cross}
For $0\le s\le \sigma_\eta/4$ the solution exists from
$-\sigma_\eta$ to zero and satisfies
\begin{equation}\label{eq:barriers}
 \begin{aligned}
 |X(-\sigma)|&\le C\sqrt{1+\sigma}
      &&(0\le\sigma\le\sigma_\eta),\\
 |X(-\sigma)|&\ge c\sqrt \sigma
      &&(2\le\sigma\le\sigma_\eta,\quad
                             |\sigma-s|\ge1/(2\sqrt \sigma)).
 \end{aligned}
\end{equation}
In \eqref{eq:srange} put $W=-\partial_s X$ at fixed $v,a$,
$k=W(0)$. Then
\begin{align}
 W(v)&=\frac{s}{q_a(\ell)}
        \exp\left(\int_{-s}^v f_X(X(u),u)\dd u\right),\label{eq:W}\\
 W(-\sigma)&\le Cs\exp\bigl(-c|\sigma^{3/2}-s^{3/2}|\bigr),\label{eq:Wbound}\\
 \int_{-\sigma_\eta}^0 W\dd v&\asymp\sqrt s,\qquad
      cs e^{-C s^{3/2}}\le k\le Cs e^{-c s^{3/2}}.\label{eq:mass}
\end{align}
These trajectories followed by the return \eqref{eq:return}
give upper arcs satisfying Lemma~\ref{lem:match} with label $s$.
\end{lemma}

\begin{proof}
We estimate the orbit, the propagation of its variations and
then the two endpoints of the upper arc.

\textbf{Step 1. Bounds on the orbit.}
Since $f(0,-\sigma)<0$ for $\sigma>0$, we have $X>0$
backwards from the crossing ($\sigma>s$) and $X<0$ forwards
($0<\sigma<s$). In either direction the rate of change of $|X|$
is $(\sigma-X^2\phi(\delta X))/Q$. At $|X|=3\sqrt{1+\sigma}$
this rate is less than $-2(1+\sigma)$ for small sections,
so $3\sqrt{1+\sigma}$ is an upper barrier in both directions.
We take $3\delta\sqrt{1+\sigma_\eta}<\rho$.

For the lower bound in \eqref{eq:barriers}, consider the last
interval of length $1/(2\sqrt\sigma)$ before reaching the
specified depth $\sigma$. The depths there lie between
$\sigma/2$ and $2\sigma$. While $|X|\le c\sqrt\sigma$, the
rate of increase is at least $c_1\sigma$, with $c_1>2c$ for
small $c$. Thus $|X|$ reaches the lower barrier within this
interval if it starts below it, and cannot cross it downwards.
The same proof applies to \eqref{eq:ric} with no upper cutoff
on $\sigma$.

\textbf{Step 2. Decay of the variation.}
Differentiation of $X(-s;s,a)=0$ gives
$(\partial_s X)(-s)=f(0,-s)$ and hence \eqref{eq:W}. Moving
away from the crossing, the variational coefficient is $f_X$
for increasing $v$ and $-f_X$ for decreasing $v$. By \eqref{eq:convex}
and \eqref{eq:barriers} it is at most $-c\sqrt\sigma$ except
where $\sigma<2$ or $|\sigma-s|<1/(2\sqrt\sigma)$. The integral
of $|f_X|+\sqrt\sigma$ over these exceptions is bounded, since
$|f_X|\le C\sqrt{1+\sigma}$ and
$|\sigma^{3/2}-s^{3/2}|\le C$ on the second exception with
$\sigma\ge2$. Integrating from any intermediate depth gives
\begin{equation*}\tag{4.10a}\label{eq:propagator}
 \exp\left(\int_{-\sigma_1}^{-\sigma} f_X(X(u),u)\dd u\right)
 \le C\exp\left(-c|\sigma^{3/2}-\sigma_1^{3/2}|\right)
\end{equation*}
for $0\le\sigma\le\sigma_1\le s$ or
$s\le\sigma_1\le\sigma\le\sigma_\eta$. Taking $\sigma_1=s$
in this bound and using \eqref{eq:W} proves \eqref{eq:Wbound}.
The inequality
$|\sigma^{3/2}-s^{3/2}|\ge\sqrt s\,|\sigma-s|$ gives the upper mass bound,
and $W\ge cs$ for $|\sigma-s|\le1/(2\sqrt s)$ gives the lower one.
Integration of $|f_X|$ up to zero also gives the lower bound on
$k$.

\textbf{Step 3. Entrance and return.}
The coefficients, the interval length and the data obtained by
differentiating at $-s$ have polynomial bounds. Since the
propagators are bounded, successive differentiation gives
polynomial bounds on variations of every fixed order, including
derivatives of $\log W$ by \eqref{eq:W}. At the entrance,
$s\le\sigma_\eta/4$ and $\sigma_\eta^{3/2}=\eta^{3/2}/\eps$.
Thus $\partial_s X(-\sigma_\eta)$ and its derivatives are
exponentially small by \eqref{eq:Wbound}.
On $\sigma_\eta/2\le \sigma\le \sigma_\eta$ the solution and
$r_+(\sigma)=(M(h-\delta^2\sigma)-\ell)/\delta$ are both comparable to
$\sqrt{\sigma_\eta}$. Their difference $E_0=X(-\sigma)-r_+(\sigma)$ satisfies
\[
 E_0'=-\lambda(\sigma)E_0-r_+'(\sigma),\qquad
 \lambda\asymp\sqrt{\sigma_\eta},\quad r_+'\asymp1/\sqrt{\sigma_\eta},
\]
where $\lambda$ is the secant slope of $f$ in $X$. Integration up to
$\sigma_\eta$, using the final interval of length $1/\sqrt{\sigma_\eta}$
for a lower bound on the forcing integral, gives
$-C/\sigma_\eta\le E_0(\sigma_\eta)\le-c/\sigma_\eta$. Hence $i\to M(y_0)$
with $\dot x<0$. Lemma~\ref{lem:exit} and \eqref{eq:return}
supply the estimates at $j$ and for the rest of the time.
The upper arc remains above $y_0$ until its final crossing
since the height change on the fast part of the jump is $O(\eps)$.
\end{proof}

\subsection{Coverage and the derivative on the other sections}
To include orbits with a shallower crossing or none at all,
let $z_0(s)$ be the value at zero of the solution of
\eqref{eq:ric} prescribed by $X(-s)=0$. It decreases strictly
for $s>0$ by \eqref{eq:W}. We supplement \eqref{eq:srange} by
\begin{equation}\label{eq:others}
 z_0(2)\le z=X(0)\le Z,\qquad
             h-\eta/4\le e\le h+\beta_0\delta^2 ,
\end{equation}
with $\beta_0>0$ small and $Z$ large.

\begin{lemma}\label{lem:charts}
The sections \eqref{eq:others} give upper arcs satisfying
Lemma~\ref{lem:match}. After closing,
\begin{equation}\label{eq:signother}
             P_z=\delta^2(\Lambda b'(z)+o(1))<0,\qquad P_e>0 .
\end{equation}
The three sections \eqref{eq:srange}, \eqref{eq:others} give
overlapping regular coordinates on a smooth curve of cycles.
They cover every sequence of pairs tending to $(0,\Gamma)$.
\end{lemma}

\begin{proof}
We verify the two signs in the indicated order and then check
the overlaps.

\textbf{Step 1. Bounded $z$.}
For \eqref{eq:ric} the solution starting at $z_0(2)$ crosses
zero at $v=-2$ and is positive at $v=-3$. All solutions in the
specified $z$-interval are bounded below by this solution on
$[-3,0]$, and large positive $X$ decreases in backward time
there. By continuous dependence the solutions for small
$\delta$ remain bounded and are positive at $-3$. For
$\sigma\ge3$ we integrate backwards with $X>0$, using the
upper barrier $\max(C_Z,3\sqrt{1+\sigma})$.
The lower barrier argument in Step~1 of Lemma~\ref{lem:cross}
gives $X\ge c\sqrt\sigma$ for $\sigma\ge4$. Thus $-f_X\le
-c'\sqrt\sigma$ there, and integration as in Step~2 gives
\eqref{eq:propagator} for $3\le\sigma_1\le\sigma\le\sigma_\eta$.
It follows that
$\int_{-\sigma_\eta}^0|\partial_z X|\dd v\le C$, and
$\partial_z X(-\sigma_\eta)$ and its derivatives are exponentially
small. The endpoint and time estimates follow as in that lemma.
The time before $v=0$ contributes $O(\delta^3)$ to $P_z$
because $\partial_z g_a(x)=\delta g_a'(x)\partial_z X$ at
fixed $a$. This gives the first sign by Lemmas~\ref{lem:exit}
and \ref{lem:match}.

\textbf{Step 2. Exits prescribed at $x_e$.}
Let $u(y;e)=x-\ell$ along the orbit with exit height $e$.
Starting at $u(e;e)=\rho$, we integrate backwards using
\[
 \eps u_y=H(u,y)=\frac{y-h+u^2\phi(u)}{q_a(\ell+u)},\qquad
 L_0(y)=\sqrt{(h-y)_++\delta^2}.
\]
On $[y_0,e]$ we have $c L_0(y)\le u\le\rho$ and
$H_u\ge c L_0(y)$. First suppose $e>h$. For
$0\le v\le(e-h)/\delta^2\le\beta_0$ the derivative of $1/X$
with respect to $-v$ is $(\phi(\delta X)+v/X^2)/Q$, bounded
above and below by positive constants while $X\ge1$. Thus
$X\ge1$ for small $\beta_0$, and $X(0)\le C/\beta_0$ when
$e=h+\beta_0\delta^2$.

For either position of the exit, on the part of the passage
with $0\le h-y\le\delta^2$ the bound
$du/d(h-y)\ge-Cu^2/\eps$ gives $u\ge c\delta$. For
$h-y\ge\delta^2$, $c\sqrt{h-y}$ is a lower barrier since the
speed there is at least $c_1(h-y)/\eps\ge c_1/\sqrt{h-y}$.
The boundary $u=\rho$ points inwards and
$H_u\ge c_2u-C|h-y|$, proving the stated bounds for small $\eta$.

On $[y_0,h-\eta/2]$ the solution contracts backwards towards
$U=M(y)-\ell$ by a secant estimate. In the increasing variable
$h-y$ we have $dU/d(h-y)=-1/F'(M(y))>0$ and the contracting
coefficient is $-H_u(U,y)<0$. Hence \eqref{eq:tube2} gives
\[
 i-M(y_0)=
 \frac{\eps}{F'(M(y_0))H_u(M(y_0)-\ell,y_0)}+O(\eps^2)<0 .
\]
Thus $\dot x<0$ at the entrance. The initial variation
$u_e(e)=-H(\rho,e)/\eps$ is exponentially damped at $y_0$.
As in Lemma~\ref{lem:cross}, differentiation gives polynomial
bounds and exponentially small derivatives involving $e$ at
the entrance. At the other endpoint we use \eqref{eq:return}.

To differentiate the time at fixed $a$, set $V=u_e+u_y$.
Differentiating $u(e;e)=\rho$ gives $V(e)=0$. Since
$\eps V_y=H_uV+H_y$, we obtain
\[
 |V(y)|\le\frac C\eps\int_y^e
 \exp\left(-\frac c\eps\int_y^w L_0(r)\dd r\right)\dd w
 \le C'/L_0(y).
\]
Indeed the average of $L_0$ on $[y,w]$ is at least a fixed
multiple of $L_0(y)$ by considering the first half when
$h-y\ge2\beta_0\delta^2$ and using $L_0\ge\delta$ otherwise.
Writing $u_e=V-u_y$ and integrating $g_a'u_y$ cancels the
term at the moving upper limit. Thus
\[
 \partial_e\int_{y_0}^e g_a(\ell+u)\dd y
   =g_a(i)+\int_{y_0}^e g_a'(\ell+u)V\dd y
   =g_a(i)+O(\sqrt\eta+\delta).
\]
For small $\eta$ both this derivative and $\calR_e$ are
bounded below by positive constants. Hence $P_e>0$ even after
the exponentially small correction in Lemma~\ref{lem:match}.

For pairs approaching $(0,\Gamma)$ on this section we also
have $dP/de\to\Lambda$. Indeed $e\to h$, so at fixed $\rho$
we can use any sufficiently small fixed $\eta$ for the same
orbits. The bound on $V$ has a constant independent of $\eta$.
For each such $\eta$, $i\to M(h-\eta)$ and $\calR_e\to-g(r)$
by \eqref{eq:return}. Thus
\[
 \limsup_{\eps\to0}|dP/de-\Lambda|
       \le |g(M(h-\eta))-g(\ell)|+C\sqrt\eta .
\]
Letting $\eta\downarrow0$ proves the limit.

\textbf{Step 3. Completeness and regularity.}
For any sequence approaching $(0,\Gamma)$ we have $e\to h$
and $|a|\le K\eps$ by Lemma~\ref{lem:match}. From entrance
to exit the trajectory stays in the box by monotonicity of $x$
on either side of its minimum. The $e$-section covers the
sequence whenever $e\le h+\beta_0\delta^2$ for small $\eps$.

If $e>h+\beta_0\delta^2$, the trajectory passes $v=0$. For
$z>0$, integration of $X'\ge cX^2$ up to exit gives
$z\le C/\beta_0$. We take $Z$ larger than this bound and the
one in Step~2. For $z<0$ there has been a leftward crossing
of $\ell$, with $d\to0$ since $\Gamma$ meets $x=\ell$ only
at $h$. If $s<1$, then $z\ge z_0(1)+o(1)>z_0(2)$ by continuous
dependence, so \eqref{eq:others} applies. For $s\ge1$ we use
\eqref{eq:srange}.

At $e=h+\beta_0\delta^2$ we are inside the $z$-interval, and
at $z=z_0(2)$ the leftward crossing persists with $1<s<3$.
No $s\ge3$ can return to the $z$-interval since at fixed $a$
we have $z_\delta(s,a)\le z_\delta(3,a)<z_0(2)$ by
\eqref{eq:W} and continuous dependence. The descriptions agree
on overlaps by uniqueness of the flow and of the match.
On the bounded $z$-interval we differentiate
$e=h+\delta^2 b_\delta(z,a(z))$ along the closed family.
By Lemmas~\ref{lem:match} and \ref{lem:exit}, $a'(z)$ is
exponentially small and
\[
 \frac{de}{dz}=\delta^2\bigl(\partial_z b_\delta+
          \partial_a b_\delta\,a'(z)\bigr)
       =\delta^2\bigl(b'(z)+o(1)\bigr)<0 .
\]
Since $b'$ is bounded away from zero, \eqref{eq:signother} gives
\[
 \frac{dP}{de}=\frac{P_z}{de/dz}
   =\frac{\Lambda b'(z)+o(1)}{b'(z)+o(1)}\longrightarrow\Lambda .
\]
On bounded $s$-intervals in \eqref{eq:srange} we have
$dz/ds=-k+O(e^{-c/\eps})$ by \eqref{eq:W} and
Lemma~\ref{lem:match}, with $k$ bounded away from zero.
Thus the intervals join in the order of increasing $e$,
decreasing $z$ and increasing $s$. Each section point with its bias
determines the whole cycle and the indicated crossing is unique.
\end{proof}

\subsection{The limit on the exceptional hemisphere}\label{sec:hemisphere}
We now show that a critical orbit must cross $\ell$ far below
$h$ in the rescaled variables. To compute the total derivative
$P_s$ along the curve of cycles, we may differentiate at fixed $a$
and evaluate at the closing bias up to an exponentially small
error. By \eqref{eq:exitgain},
\eqref{eq:W} and Lemma~\ref{lem:match} this gives
\begin{equation}\label{eq:Ps}
 \delta^{-2}P_s=kD_\delta(z_\delta,a)
          -\delta\int_{-\sigma_\eta}^0 g_a'(\ell+\delta X) W\dd v
          +O(e^{-c/\eps}).
\end{equation}
Here $W$ is the partial variation at fixed $a$. The factor $k$
in the exit term comes from $\partial_s z_\delta=-k$.
The error admits two more $s$ derivatives with the same bound
after decreasing $c$. On bounded $s$-intervals of
\eqref{eq:srange}, $kD_\delta$ is bounded below by a positive
constant by Lemmas~\ref{lem:exit} and \ref{lem:cross}, whereas
the integral is $O(\sqrt s)$. Hence $P_s>0$ there. Since
$dz/ds=-k+O(e^{-c/\eps})$,
Lemma~\ref{lem:exit} gives, on these same intervals,
\[
 \frac{de}{ds}=\delta^2\bigl(-k b'(z_\delta)+o(1)\bigr)>0,\qquad
 \frac{dP}{de}=\frac{P_s}{de/ds}
  =\frac{-\Lambda k b'(z_\delta)+o(1)}{-k b'(z_\delta)+o(1)}
  \longrightarrow\Lambda .
\]
Combining this limit with Steps~2 and~3 of the proof of
Lemma~\ref{lem:charts}, we obtain
\begin{equation*}\tag{4.13a}\label{eq:exitlimit}
                  \frac{dP}{de}\longrightarrow\Lambda
\end{equation*}
along every sequence approaching $(0,\Gamma)$ on either
section in \eqref{eq:others} or on \eqref{eq:srange} with
bounded $s$.

By Lemma~\ref{lem:charts}, \eqref{eq:signother} and the sign
of $P_s$ for bounded $s$, every critical sequence approaching
$(0,\Gamma)$ must eventually lie in \eqref{eq:srange} with
\begin{equation}\label{eq:escape}
                   s\to\infty,\qquad d=\delta^2s\to0.
\end{equation}
For any sequence on the closed family in \eqref{eq:srange},
even with bounded $s$, we have
\begin{equation*}\tag{4.14a}\label{eq:approach}
              d\to0\quad\Longrightarrow\quad(a,\calO)\to(0,\Gamma).
\end{equation*}
Indeed $a=O(\eps)$ by Lemma~\ref{lem:match}. By \eqref{eq:barriers}
the excursion to the left is at most $C\delta\sqrt{1+s}$,
and the exit tends to $h$ by Lemma~\ref{lem:exit}.
On every fixed closed interval of heights in $[y_0,h)$ the
backwards contraction towards $M$ used in Lemma~\ref{lem:cross}
gives uniform convergence. The lower arc converges by
\eqref{eq:tube} and \eqref{eq:gauss}. The rightward arc
covers the limiting jump and returns along $R$ by \eqref{eq:return}
and its proof.

We prove the geometric assertion of Theorem~\ref{th:lift} for
every sequence satisfying \eqref{eq:escape}. The uniform
localization of all critical points in a fixed neighborhood will
follow in Section~\ref{sec:count}.

\begin{proposition}\label{prop:limit}
Under \eqref{eq:escape} the lifted orbits converge to the set in
Theorem~\ref{th:lift}, and
\begin{equation}\label{eq:min}
                       \ell-\min x\sim\sqrt{2d}.
\end{equation}
\end{proposition}

\begin{proof}
We first identify the limiting orbit at bounded rescaled
heights. We then follow the moving crossing to the equator
and check that these two limits account for every direction.

\textbf{Step 1. The interior orbit.}
On compact $v$-intervals up to zero, \eqref{eq:barriers} and
\eqref{eq:inner} give compactness. Every limit solves
\eqref{eq:ric} and satisfies
$-C\sqrt\sigma\le X(-\sigma)\le-c\sqrt\sigma$ for $\sigma\ge2$.
For two such solutions $X_1,X_2$ the difference satisfies
$(X_1-X_2)'=\tfrac12(X_1+X_2)(X_1-X_2)$. Integrating from
$-\sigma$ to zero gives
$|X_1(0)-X_2(0)|\le C\sqrt\sigma\,e^{-c\sigma^{3/2}}$.
Letting $\sigma\to\infty$ proves uniqueness.
In the coordinates $x_2=2^{-2/3}X$, $y_2=-2^{-1/3}v$ of
\cite[(2.16), Proposition~2.3]{KSfold}, this is the orbit
of $dx_2/dy_2=y_2-x_2^2$ asymptotic to the left branch of
$y_2=x_2^2$.

To identify the exit, put $\xi=-2^{-1/3}v$. The substitution
$X=2^{2/3}p'(\xi)/p(\xi)$ gives $p''=\xi p$. The decaying
Airy solution has the required bounds at $+\infty$, and its
first zero as $\xi$ decreases is
$\alpha_1$ \cite[\S\S9.7(ii), 9.9(i)]{DLMF}. Thus the limit
is \eqref{eq:airy}, with $z_*:=X_*(0)$ and $b(z_*)=b_*$.
The convergence extends to compact subintervals of $(-\infty,b_*)$.
Applying Lemma~\ref{lem:exit} to the convergent initial values
now gives the limit of the rescaled exit height,
\begin{equation}\label{eq:zstar}
 z_\delta\to z_*,\qquad
 \frac{e-h}{\delta^2}=b_\delta(z_\delta,a)\longrightarrow b(z_*)=b_* .
\end{equation}

\textbf{Step 2. The equatorial arc.}
The crossing $X(-s)=0$ recedes to $v=-\infty$, outside
every compact interval used in Step~1. To follow it, set
\begin{equation}\label{eq:theta}
 \theta=\sqrt s(v+s),\qquad Y(\theta)=X(v)/\sqrt s,\qquad
 \tau=s^{-3/2}=\eps/d^{3/2}.
\end{equation}
In particular $\delta\sqrt s=\sqrt d$ and
$v=-s(1-\tau\theta)$. By \eqref{eq:inner} and continuous
dependence,
\begin{align}
 Y_\theta&=\mathcal F(Y,\theta):=
 \frac{-1+\tau\theta+Y^2\phi(\sqrt d\,Y)}{q_a(\ell+\sqrt d\,Y)},
               \qquad Y(0)=0,\label{eq:Y}\\
 Y(\theta)&\longrightarrow -\sqrt2\tanh(\theta/\sqrt2)
                      \quad\text{on compact intervals}.\label{eq:tanh}
\end{align}
Indeed, the limiting equation is $Y_\theta=Y^2/2-1$ with
$Y(0)=0$. In the coordinates of \eqref{eq:rays},
\[
 \chi=\frac{Y}{\sqrt{1-\tau\theta}},\qquad
 E=\frac{\tau}{(1-\tau\theta)^{3/2}}.
\]
For each fixed $\theta$, $E\to0$ and
$\chi\to-\sqrt2\tanh(\theta/\sqrt2)$. As $\theta$ increases
over the real line, these limits trace the open equatorial arc
from $\sqrt2$ to $-\sqrt2$. Both endpoints belong to the limit
by closure.

\textbf{Step 3. Exhaustion of the directions.}
Consider any sequence of points on the cycles tending to the
jump. They eventually lie on the passage through the box.
Since the rescaled exit height tends to $b_*$, we need only
consider $\sigma=-v\to\infty$ and bounded $v$, after passage
to a subsequence.

If $\sigma\to\infty$, then $\sigma/\sigma_\eta\to0$.
For bounded $\sqrt\sigma(s-\sigma)$ we have $s/\sigma\to1$,
so $\theta$ stays bounded and \eqref{eq:tanh} applies.
Otherwise we pass to a subsequence with
$\sqrt\sigma(s-\sigma)\to\pm\infty$ and center
\eqref{eq:theta} at $\sigma$ in place of $s$. The crossing
now has coordinate $\sqrt\sigma(\sigma-s)$ and escapes every
compact interval. Since both ends of the rescaled interval
recede to infinity in opposite directions, every limit is an
entire solution of $Y_\theta=Y^2/2-1$. It is bounded by
\eqref{eq:barriers} and has one sign. The only such solutions
are the constants $\pm\sqrt2$.

For bounded $v$ we may assume $v$ converges. If the limit is
less than $b_*$, Step~1 gives \eqref{eq:airy}, whose incoming
direction is $-\sqrt2$ by the Airy asymptotics. The only other
possible limit is $b_*$ by \eqref{eq:zstar}. In this case
$X\to+\infty$, since $X$ increases for $v>0$ and $X_*$ has a
pole at $b_*$. The resulting direction is horizontal to the
right. It is attained, for example, at $X=\delta^{-1/2}$ on
departure.

At the minimum of $x$ we have $N=0$ with $0\le\sigma\le s$,
so $|X|\le(1+o(1))\sqrt{2s}$. Conversely, by \eqref{eq:tanh}
we have $\liminf(\ell-\min x)/\sqrt{2d}\ge\tanh(\theta/\sqrt2)$
for every fixed $\theta>0$. Letting $\theta\to\infty$ proves
\eqref{eq:min}.
\end{proof}

In particular, suppose that a sequence approaching $(0,\Gamma)$
has a limiting passage from $M$ directly through the interior
of the hemisphere to $+x$. On the crossing section we must
have bounded $s$. Otherwise a subsequence would satisfy
\eqref{eq:escape} and hence contain the equatorial arc in its
limit by Proposition~\ref{prop:limit}. Thus \eqref{eq:exitlimit}
applies and $dP/de\to\Lambda$, with $\Lambda=3$ for van der Pol.

\subsection{The time and the projection to the bias}
To use the bias as a coordinate at a critical period, we
establish hyperbolicity there. We estimate the same integral
with two weights. With weight $1$ it gives the slow period to
logarithmic accuracy at the actual value $z_\delta$. With
weight $F'$ it gives $-\eps\log\mu$, where $\mu$ is the
nontrivial Floquet multiplier. We retain the first corrections
in case the limiting integral vanishes.

For a smooth weight $\omega$ put $V_\omega=\omega g$ and extend
$1/p_0=F'/\psi$ by zero at $\ell$. Define the signed integrals
and the change per unit exit height by
\[
 \begin{split}
 P_0^\omega&=\int_\ell^r\frac{\omega(x)}{p_0(x)}\dd x,\qquad
 \Lambda_\omega=V_\omega(\ell)-V_\omega(r),\\
 \Delta_\omega(\lambda)&=\int_\lambda^h
       \bigl(V_\omega(M(y))-V_\omega(L(y))\bigr)\dd y .
 \end{split}
\]
For $\omega=1$ these quantities are $P_0,\Lambda,\Delta$.
The following estimate uses $R_\delta=\log(1/\delta)$.

\begin{lemma}\label{lem:weighted}
Uniformly in \eqref{eq:srange} on the closed cycles,
\begin{align}
 \eps\oint\omega(x)\dd t
 &=P_0^\omega-\Delta_\omega(h-d)+\delta^2\Lambda_\omega b(z_\delta)
       \notag\\
 &\quad+\eps\bigl(V_\omega'(\ell)+K_f\Lambda_\omega\bigr)R_\delta
             +O(\eps).\label{eq:weighted}
\end{align}
\end{lemma}

\begin{proof}
We compute the two logarithmic contributions on opposite sides
of $v=0$.

\textbf{Step 1. Approach to fold height.}
For $\sigma\ge1$ let $r_\pm(\sigma)$ be the positive and negative roots
of $N(X,-\sigma)=0$. Use $r_+$ for $\sigma>s$ and $r_-$ for $\sigma<s$.
By \eqref{eq:signed}, $\zeta(\ell+\delta r_\pm)=\pm\delta\sqrt{2\sigma}$.
Hence for $1\le\sigma\le\sigma_\eta$ we have
\[
 r_\pm=\pm\sqrt{2\sigma}+O(\delta \sigma),\qquad
 r_\pm'=\pm1/\sqrt{2\sigma}+O(\delta).
\]
By \eqref{eq:convex}, $f_X(r_\pm,-\sigma)=\pm\sqrt{2\sigma}
+O(\delta\sigma)$. Since $r_\pm'$ and $f_X(r_\pm,-\sigma)$
change sign together, the same displacement cancels the
leading residual on both branches. For $Z=r_\pm-1/(2\sigma)$,
\[
 Z'+f(Z,-\sigma)
 =r_\pm'-\frac{f_X(r_\pm,-\sigma)}{2\sigma}
               +O(\sigma^{-2})=O(\delta+\sigma^{-2}).
\]
The secant coefficient from
$X(-\sigma)$ to $Z$ has the sign of $r_\pm$ and modulus at least
$c\sqrt \sigma$ for $\sigma\ge \sigma_0$ large. Indeed $X(-\sigma)$ has that sign
or is zero, $|Z|\ge c_1\sqrt \sigma$, $|f_X(0,-\sigma)|\le C\delta \sigma$
and $f_{XX}\ge1/2$. For $\sigma>s$ we integrate in increasing
$\sigma$ with $X>0$, and for $\sigma<s$ in decreasing $\sigma$
with $X<0$. In each direction the secant propagator satisfies
the bound in \eqref{eq:propagator} by integration of the
coefficient. Its integral from any initial depth
$\sigma_1\ge\sigma_0$ on that side is at most $C/\sqrt{\sigma_1}$.
On each nonempty interval we start at $\sigma_1=s$ if
$s\ge\sigma_0$ and at $\sigma_1=\sigma_0$ otherwise. The
initial error $O(\sqrt{\sigma_1})$ thus contributes $O(1)$
to the integrated error. For the residual we interchange
the order of integration and apply the same propagator bound
starting at each depth $\sigma$. This gives
\begin{equation}\label{eq:tracking}
 \int_{1}^{\sigma_\eta}|X(-\sigma)-r_\pm(\sigma)+1/(2\sigma)|\dd \sigma
 \le C+C\int_{\sigma_0}^{\sigma_\eta}(\delta+\sigma^{-2})\frac{\dd \sigma}{\sqrt \sigma}
 \le C'.
\end{equation}
For bounded $\sigma$ we used \eqref{eq:barriers}. Replacing
$a$ by zero in the density costs $O(\eps)$ in slow time.
Relative to following $M$ up to $h-d$ and $L$ thereafter,
the correction is
\[
 \eps\int_1^{\sigma_\eta}
 (V_\omega'(\ell)+O(\delta\sqrt \sigma))(X(-\sigma)-r_\pm(\sigma))\dd \sigma+O(\eps)
     =-\eps V_\omega'(\ell) R_\delta+O(\eps)
\]
by \eqref{eq:tracking}, since
$\tfrac12\log\sigma_\eta=R_\delta+O(1)$.

\textbf{Step 2. Departure and return.}
We compare the actual trajectory with the solution of
\eqref{eq:ric} starting at the same $z=z_\delta$. Up to a fixed
large $X_1$ the errors in $v$ and in the weighted slow time
divided by $\delta^2$ are $O(\delta)$ by smooth dependence.
Beyond $X_1$ write $v_\delta(X),v_0(X)$ for the inverse heights.
By \eqref{eq:inverse} the derivatives in $X$ of the height and
rescaled weighted time both have the form $A/N$, with $A=q_a$
and $A=\omega$, respectively. Denote the value and $x$ derivative
of $A$ at $\ell$ for $a=0$ by $A_f,A'_f$. In both cases,
\begin{align}
 \frac{A(\ell+\delta X)}{N(X,v_\delta)}
       -\frac{A_f}{v_0+X^2/2}
 &=\frac{\delta}{X}(2A'_f-4A_f\phi'(0))\notag\\
 &\quad +O\left(\delta^2+\frac{\delta}{X^3}
                   +\frac{|v_\delta-v_0|}{X^4}\right).\label{eq:tail}
\end{align}
This follows by Taylor expansion at fixed height, then changing
the height, using $v_\delta,v_0=O(1)$ and $|a|\le K\eps$.
For $A=q_a$, Gronwall's inequality gives
$|v_\delta-v_0|\le C\delta(1+\log X)$. Thus the error in
\eqref{eq:tail} integrates to $O(\delta)$ up to $\rho/\delta$
in both cases. The omitted limiting tail costs $O(\delta)$ too.
Since $\phi'(0)=-F'''(\ell)/6$, we get
\[
 \begin{split}
 e-h&=\delta^2 b(z)+\eps K_f R_\delta+O(\eps),\\
 \eps\int_{v=0}^{\rm exit}\omega\dd t
 &=\delta^2\omega(\ell)b(z)+
   \eps\bigl(2V_\omega'(\ell)+K_f\omega(\ell)\bigr)R_\delta+O(\eps).
 \end{split}
\]
By \eqref{eq:return} the change in the regular return relative
to starting at $h$ is $-V_\omega(r)(e-h)+O(\eps)$, since
$(e-h)^2=O(\delta^4)$. Together with Step~1 the coefficient
of $\eps R_\delta$ is therefore
\[
 -V_\omega'(\ell)+2V_\omega'(\ell)
       +K_f\bigl(\omega(\ell)-V_\omega(r)\bigr)
 =V_\omega'(\ell)+K_f\Lambda_\omega .
\]
Adding the lower arc from \eqref{eq:lower} gives \eqref{eq:weighted}.
\end{proof}

We now show why no hypothesis about the sign of the limiting
divergence integral is needed at a critical period.

\begin{proposition}\label{prop:projection}
Along \eqref{eq:escape} the cycles are eventually hyperbolic and
$da/ds\ne0$. They are attracting if $P_0^{F'}\ge0$ and repelling
if $P_0^{F'}<0$.
\end{proposition}

\begin{proof}
By the planar variational equation the nontrivial multiplier
is $\mu=\exp(-\oint F'\dd t)$. Thus the left side of
\eqref{eq:weighted} for $\omega=F'$ is $-\eps\log\mu$.
If $P_0^{F'}\ne0$, then $-\log\mu$ has the sign of $P_0^{F'}$
for small $\eps$.

Suppose $P_0^{F'}=0$. For small $d>0$ we have
$\Delta_{F'}(h-d)<0$, since $F'$ is negative on $M$ and
positive on $L$. Also $\Lambda_{F'}=-F'(r)g(r)>0$. Hence
both $-\Delta_{F'}(h-d)$ and $\delta^2\Lambda_{F'} b(z_\delta)$
are positive. By \eqref{eq:zstar} the latter has order $\delta^2$,
which dominates the logarithmic term and the error. Thus
$\mu<1$ also when the leading integral vanishes.

To see the projection directly, write $y_L,y_R$ for the heights
at $x=0$ obtained backwards and forwards from $X(-s)=0$,
respectively, at fixed $a$. At the crossing the determinant of
the vector field and the $s$ variation $(0,-\delta^2)$ equals
$\delta^4s$. The determinant evolves by the divergence.
Differentiating the hitting time adds only a multiple of the
field to the second column. Thus at $x=0$ the determinant is
$\dot x\,\partial_s y_L$ or $\dot x\,\partial_s y_R$.
At the match $\dot x=-\eps p(0)<0$, and the two passages
differ by one full period. Hence $\partial_s y_L<0$ and
$\partial_s y_R=\mu\,\partial_s y_L$.
Differentiating $y_L-y_R=-\eps\Phi$ at fixed $a$ gives
$-\eps\Phi_s=(1-\mu)\partial_s y_L$. Along the closed family
$\Phi_s+\Phi_a\,da/ds=0$, so by \eqref{eq:phia}
\[
                \frac{da}{ds}=\frac{(1-\mu)\partial_s y_L}
                                           {\eps\Phi_a}\ne0 .
\]
\end{proof}

\section{Reduction of the period derivative}\label{sec:variation}

To determine the sign of the period derivative in
\eqref{eq:Ps} we compare the two terms
\[
 kD_\delta(z_\delta,a)
 \qquad\text{and}\qquad
 \delta\int_{-\sigma_\eta}^0 g_a'(\ell+\delta X)W\dd v .
\]
Both can be small at the same depth. If $g'(\ell)=0$, comparing
the densities on the two roots alone can miss a leading term
in the integral. Indeed, the part of $g_a$ even in the signed
coordinate $\zeta$ of \eqref{eq:signed} has the same value on
both roots, but the orbit moves between them. By subtracting
an exact differential we isolate three possible contributions
to the average, from the difference in \eqref{eq:finite}, the
even part of the density and the bias in \eqref{eq:formal}.

\subsection{The exact variation}
We work on the section \eqref{eq:srange}. For the part of
the trajectory from $y_0$ to $h$ put $H(x)=h-F(x)$, $D=h-y$.
Then $H=\zeta^2/2$, $\zeta'(\ell)=1$. Write
\begin{equation}\label{eq:split}
              g_a(x)=A(H(x),a)+\zeta(x) C(H(x),a).
\end{equation}
Set $A(D)=A(D,0)$ and $C(D)=C(D,0)$.
These functions are smooth up to $D=0$ by taking the even part
and dividing the odd part by $\zeta$. In particular $A(0)=1$
and $C(D)=BD^n+O(D^{n+1})$ by \eqref{eq:finite}, since
$M(h-D)-L(h-D)=2\sqrt{2D}(1+O(D))$. With
$J_a^0=(1+aA)^2-2a^2 D C^2$ we have, by $g_a=g/(1+ag)$,
\begin{equation}\label{eq:bias}
 C(D,a)=\frac{C}{J_a^0},\qquad
 A(D,a)=\frac{A}{1+aA}-\frac{2aD C^2}{(1+aA)J_a^0} .
\end{equation}

To measure the effect of the displacement from $y=F(x)$ on
the even part, set
\[
 E_a(U,D)=\frac{A(U,a)-A(D,a)}{U-D}
           =\int_0^1\partial_1 A(D+u(U-D),a)\dd u .
\]
Along the trajectory we have $H-D=y-F(x)$, so
$(H-D)\dd y=\eps q_a(x)\dd x$. Put
$B_a(x,D)=\int_\ell^x q_a(t)E_a(H(t),D)\dd t$.
Since $\dd D=-\dd y$,
\begin{equation}\label{eq:exact}
 (A(H,a)-A(D,a))\dd y=\eps\,dB_a+\eps\,\partial_D B_a\dd y .
\end{equation}
Apart from $A(D,a)\dd y$ and the exact differential, the
remaining density is $\zeta C(H,a)+\eps\partial_D B_a$.
Its $x$ derivative is
\begin{equation}\label{eq:J}
 J(x,D,a,\eps)=\partial_x\bigl(\zeta C(H,a)\bigr)
                       +\eps q_a(x)\partial_D E_a(H,D).
\end{equation}

For the exponential dependence on $s$ use
\begin{equation}\label{eq:w}
 \kappa=2\sqrt2/3,\qquad w=\kappa s^{3/2},\qquad
             \frac{dw}{ds}=\sqrt{2s},\qquad P_d=\sqrt{2d}\,T_w.
\end{equation}
Define the average of $J$ and the contribution from the exit by
\begin{align}
 \calA_s J&=\frac{1}{2\sqrt{2s}}\int_{-\sigma_\eta}^0
             J(\ell+\delta X,-\delta^2v,a,\eps)W(v)\dd v,
                                                  \label{eq:average}\\
 \widehat D_\delta(z,a)&=D_\delta(z,a)-
       \delta^2 Q(z)E_a(H(\ell+\delta z),0),\notag\\
 \calG&=\frac{k\,\widehat D_\delta(z_\delta,a)}
                         {2\delta\sqrt{2s}} .\label{eq:G}
\end{align}
Here and below we evaluate these expressions at the closing
bias. By Lemma~\ref{lem:exit}, $\widehat D_\delta$ is bounded
below by a positive constant. Using \eqref{eq:exact} to
compute the variation at fixed $a$, we obtain
\begin{equation}\label{eq:slope}
              T_w/2=\calG-\calA_s J+O(e^{-c/\eps}).
\end{equation}
Indeed, at fixed $a$ the integral of $A(D,a)$ from $y_0$ to
$h$ is independent of $s$. Since $\partial_s x=-\delta W$
at fixed $v$, the variation of the remaining density replaces
$g_a'$ by $J$ in \eqref{eq:Ps}. At $v=0$ the endpoint term
$\eps B_a$ contributes
$-\eps\delta k Q(z_\delta)E_a(H(\ell+\delta z_\delta),0)$
to $P_s$, giving the correction in $\widehat D_\delta$.
The entrance variation is exponentially small. We now use
$T_w=P_s/(\eps\sqrt{2s})$.

By Lemma~\ref{lem:match} the error in \eqref{eq:slope} remains
exponentially small after two more derivatives in $\log s$.
We write $\calD=\partial_{\log s}=\partial_{\log d}$ for this
derivative along the closed family at fixed $\eps$.

\subsection{The exponentially decreasing contribution}
To count critical points on the logarithmic scale we need the
decay rate of $\calG$. To locate the peak to within $o(1)$
in $w$ as in \eqref{eq:wlog}, we also need the prefactor $A_*$
in \eqref{eq:sharp}. An estimate of $z_\delta-z_*$ will
control the exit term in the period expansion \eqref{eq:time}.

\begin{lemma}\label{lem:transmission}
Along \eqref{eq:escape},
\begin{equation}\label{eq:logs}
 \partial_w\log\calG\to-1,\qquad
 z_\delta=z_*+O(\delta+e^{-w}).
\end{equation}
If also $w=O(R_\delta)$, then
\begin{equation}\label{eq:sharp}
           \calG\sim A_* e^{-w}/\delta,\qquad
           A_*=\frac{\Lambda}{2^{5/3}\pi\Ai'(\alpha_1)^2}.
\end{equation}
\end{lemma}

\begin{proof}
The weight $W$ concentrates in a height interval
$v+s=O(s^{-1/2})$ centered at the crossing $X(-s)=0$.
We use this concentration to compute the logarithmic derivative,
then compare the passage from the crossing to $v=0$ with the
Airy equation to calculate the coefficient.

\textbf{Step 1. Logarithmic derivative.}
Use \eqref{eq:theta} and define
\begin{equation}\label{eq:kernel}
 \calK(\theta)=W(-s+\theta/\sqrt s)/s
    =\frac1{q_a(\ell)}
      \exp\left(\int_0^\theta \partial_Y \mathcal F(Y(u),u)\dd u\right)
\end{equation}
on $-\sqrt s(\sigma_\eta-s)\le\theta\le s^{3/2}$, with $\mathcal F$ as
in \eqref{eq:Y}. By \eqref{eq:Wbound} and \eqref{eq:tanh},
$\calK\le C e^{-c|\theta|}$ and
$\calK\to\sech^2(\theta/\sqrt2)$ locally uniformly.
Thus the integral of $\calK$ over $|\theta|>A$ is $O(e^{-cA})$,
although $X$ itself is of order $\sqrt s$ at each fixed
$\theta\ne0$ by \eqref{eq:tanh}. At fixed $a$,
differentiation of \eqref{eq:W} gives
\[
 \partial_s\log k=\frac1s+f_X(0,-s)-\int_{-s}^0 f_{XX} W\dd v.
\]
After division by $\sqrt{2s}$ the first two terms tend to zero
by \eqref{eq:convex}. For the integral,
$f_{XX}=\partial_Y^2\mathcal F\to1$ on compact $\theta$-intervals,
and hence by dominated convergence
\[
 \frac1{\sqrt{2s}}\int_{-s}^0 f_{XX}W\dd v
     =\frac1{\sqrt2}\int_0^{s^{3/2}} f_{XX}\calK\dd\theta
     \ \longrightarrow\
          \frac1{\sqrt2}\int_0^\infty\sech^2(\theta/\sqrt2)\dd\theta=1 .
\]
At fixed $a$ the $s$ derivative of
$\widehat D_\delta(z_\delta,a)$ is $O(k)$. The partial $a$
derivatives of $\log k$ and $\widehat D_\delta$ have polynomial
bounds, whereas $da/ds$ is exponentially small. Thus along
the closed family
\[
 \partial_w\log\calG
 =\frac{1}{\sqrt{2s}}\left(\left.\partial_s\log k\right|_a
                  -\frac1{2s}+O(k)\right)+o(1)\longrightarrow-1 .
\]

\textbf{Step 2. Comparison with the Riccati equation.}
Let $X^0$ solve \eqref{eq:ric} with $X^0(-s)=0$. Both $X$
and $X^0$ satisfy \eqref{eq:barriers} with $X,X^0<0$ for
$0<\sigma<s$. By \eqref{eq:convex} the secant slope of $f$
between them is at most $-c\sqrt\sigma$ when
$2\le\sigma\le s$ and $s-\sigma\ge1/(2\sqrt\sigma)$.
As in Step~2 of Lemma~\ref{lem:cross}, the integral of the
absolute slope over the remaining depths in $[0,s]$ is bounded.
Thus \eqref{eq:propagator} holds for the secant slope on
$0\le\sigma\le\sigma_1\le s$. The residual of $X^0$ in
\eqref{eq:inner} has modulus at most $C\delta(1+\sigma)^{3/2}$.
Integrating against the propagator to zero, bounded by
$C e^{-c\sigma^{3/2}}$, gives $z_\delta-X^0(0)=O(\delta)$.
For the whole interval the uniform bound on the propagators
suffices to give $\sup_{[-s,0]}|X-X^0|\le C\delta(1+s)^{5/2}$.
If $w=O(R_\delta)$, it follows from \eqref{eq:convex} and
\eqref{eq:W} that $\log(k/k^0)=O(\delta(1+s)^{7/2})=o(1)$,
where $k^0$ denotes the variation for \eqref{eq:ric}.

In the variable $\xi=-2^{-1/3}v$ the Airy function combination
for $X^0$ is $p=\Ai+\alpha_s\Bi$, with
$\alpha_s=-\Ai'(\xi_s)/\Bi'(\xi_s)$ and $\xi_s=2^{-1/3}s$.
We use \cite[(9.2.7), (9.7.6), (9.7.8)]{DLMF},
\[
 \Ai\Bi'-\Ai'\Bi=1/\pi,\qquad
 -2\Ai'(\xi)\sim\frac{\xi^{1/4}}{\sqrt\pi}e^{-2\xi^{3/2}/3},
 \quad \Bi'(\xi)\sim\frac{\xi^{1/4}}{\sqrt\pi}e^{2\xi^{3/2}/3}
\]
as $\xi\to+\infty$. Thus $\alpha_s\sim e^{-w}/2$ and
$X^0(0)=z_*+O(e^{-w})$. Since $p(\xi_s)=1/(\pi\Bi'(\xi_s))$,
integration of $X^0$ in \eqref{eq:W} gives
\[
             k^0=s\frac{p(\xi_s)^2}{p(0)^2}
               \sim\frac{2^{1/6}\sqrt s}{\pi\Ai(0)^2}e^{-w}.
\]
Now let $p=\Ai+\alpha\Bi$ and vary $\alpha$ near zero.
By the Wronskian, $dX(0)/d\alpha$ at zero is
$2^{2/3}/(\pi\Ai(0)^2)$. Implicit differentiation of
$p(-2^{-1/3}b)=0$ at $b=b_*$ gives
$db/d\alpha=-2^{1/3}/(\pi\Ai'(\alpha_1)^2)$ there.
Dividing $db/d\alpha$ by $dX(0)/d\alpha$ gives
$-b'(z_*)=2^{-1/3}\Ai(0)^2/\Ai'(\alpha_1)^2$.
Together with Lemma~\ref{lem:exit} this proves \eqref{eq:sharp}.
\end{proof}

\subsection{Three terms in the average}
The average \eqref{eq:average} can be approximated by an integral
at fixed height. For $d>0$ set
\begin{equation}\label{eq:J0}
 J_0(d,a,\eps)=\frac{1}{2\sqrt{2d}}
       \int_{L(h-d)}^{M(h-d)} J(x,d,a,\eps)\dd x .
\end{equation}
It extends smoothly to $d=0$ by the signed coordinate $\zeta$.
The coefficients in its expansion can be read from
\eqref{eq:bias} and \eqref{eq:aj}. Write $A_j=A^{(j)}(0)/j!$.
We form a polynomial $\Pi$ by the following rules.
\begin{itemize}
\item Include $B d^n$ from \eqref{eq:finite}.
\item If $A_j\ne0$ for some $2\le j\le n$, use the least such $j$
and include $\beta\eps d^m$, where
\begin{equation}\label{eq:beta}
             m=j-2,\qquad
             \beta=A_j c_j,\qquad
             c_j=\sum_{i=0}^{j-2}\frac{j-1-i}{2i+1}.
\end{equation}
\item If $A_1\ne0$ and $a_p\ne0$ for some $1\le p\le n-1$,
use the least such $p$ and include $\gamma\eps^{p+1}$ where
$\gamma=-A_1^2 a_p$.
\end{itemize}
Thus, omitting absent terms, we use
\begin{equation}\label{eq:poly}
 \Pi=B d^n+\beta\eps d^m+\gamma\eps^{p+1},\qquad
 V=|B|d^n+|\beta|\eps d^m+|\gamma|\eps^{p+1}.
\end{equation}
We measure errors relative to $V$ so that the bounds remain
useful even where the terms of $\Pi$ cancel. To compare peak
heights we also need to show that the coefficient of $\tau$
in the error is $O(V\sqrt d)$.

\begin{proposition}\label{prop:average}
Under \eqref{eq:escape}, for $i=0,1,2$ we have
\begin{align}
 \calD^i(\calA_s J-J_0)&=O\bigl(V(\sqrt d\,\tau+\tau^2)\bigr),
                                                 \label{eq:precision}\\
 \calD^i(J_0-\Pi)&=o(V).\label{eq:leading}
\end{align}
The first estimate also holds for $s\to\infty$ and $d$ in a
sufficiently small fixed interval $0<d\le d_0$, $d_0<\eta/4$.
In particular if $d\to d_1\in(0,d_0]$ and $\eps\to0$, then
$\calA_s J\to C(d_1)$.
\end{proposition}

\begin{proof}
We first factor out the powers of $d$ and $\eps$ in $J$ and
compute their coefficients at fixed height. We then compare the
crossing in \eqref{eq:Y} with the autonomous one at $\tau=0$.
A symmetry at $d=0$ will account for the factor $\sqrt d$ in
the linear error.

\textbf{Step 1. Factorization at the crossing.}
With $r_d=\sqrt d$, the variables in \eqref{eq:theta} give
\[
 x=\ell+r_d Y,\qquad H=dY^2\phi(r_d Y),\qquad
 D=d(1-\tau\theta).
\]
In \eqref{eq:J} the contribution from the odd part of
\eqref{eq:split} is
$\zeta'(x)(C(H,a)+2H\partial_1 C(H,a))$. By \eqref{eq:bias}
it is $d^n$ times a smooth function of $r_d,Y,a$ that is even
in $Y$ at $r_d=0$.

For the even contribution we use
\[
 \partial_D E_a(H,D)=\int_0^1(1-u)\partial_1^2 A(D+u(H-D),a)\dd u .
\]
Suppose first that $n\ge2$. If the second term of
\eqref{eq:poly} is absent, use $m=n-1$ in this proof.
In either case $A(U)=1+A_1 U+U^{m+2}A_{\rm rem}(U)$ with
smooth remainder. From \eqref{eq:bias} we obtain
\begin{equation}\label{eq:decomp}
 \partial_1^2 A(U,a)=U^m B_1(U,a)
              -\frac{2aA_1^2}{(1+a(1+A_1 U))^3}
\end{equation}
with $B_1$ smooth. Indeed the difference from
$(1+A_1U)/(1+a(1+A_1U))$ before differentiating is divisible
by $U^{m+2}$, since $UC(U)^2=O(U^{2n+1})$.
Thus the even contribution in \eqref{eq:J} is a sum of smooth
factors times $\eps d^m$ and, if $A_1\ne0$, $\eps a$.
After factoring out these powers, each function depends on
$r_d,Y,\tau\theta,a$ and is even in $Y$ at $r_d=0$.
For $n\le1$ we need only factor out $\eps$ from the even
contribution. The resulting smooth factor is again even in $Y$
at $r_d=0$.

At the closing bias all these prefactors are $O(V)$ in
absolute value. Indeed, for $n\ge2$ the absence of $j$ in
\eqref{eq:beta} leaves $\eps d^{n-1}$. If $A_1\ne0$ and no
$p$ occurs in \eqref{eq:poly}, then $\eps a=O(\eps^{n+1})$
by \eqref{eq:formal}. Both bounds are $o(d^n)$ since
$\eps/d=\delta/s\to0$. For $n\le1$ the same conclusion holds
for the extra factor $\eps$. These estimates persist under two
$\calD$ derivatives because the derivatives of the bias are
exponentially small.

\textbf{Step 2. Integration at fixed height.}
At the endpoints in \eqref{eq:J0} we have
$\zeta=\pm\sqrt{2d}$ and $H=d$. Thus integrating
$\partial_x(\zeta C(H,a))$ gives exactly $C(d,a)$ after
normalization. For the even term from $A_jU^j$ at $a=0$,
\[
 \partial_D\frac{H^j-D^j}{H-D}
          =\sum_{i=0}^{j-2}(j-1-i)H^i D^{j-2-i}.
\]
At $D=d$, substitution $\zeta=\sqrt{2d}\,v$ in
\eqref{eq:J0} gives $H^i D^{j-2-i}=d^{j-2}v^{2i}$.
Since $q_0(\ell)=\zeta'(\ell)=1$ and
$\tfrac12\int_{-1}^1v^{2i}\dd v=1/(2i+1)$, we get
the coefficient \eqref{eq:beta}.
The second term of \eqref{eq:decomp} gives
$-\eps a A_1^2(1+O(d+|a|))$ after the integration in $u$ and
the same substitution. All integrated factors are smooth in
$d,a$ by symmetry of the integration interval in $\zeta$.
In particular for $n\ge2$ there are smooth $J_1,J_2,J_3$ with
\begin{equation}\label{eq:Jform}
     J_0=d^n J_1(d,a)+\eps d^m J_2(d,a)+\eps a J_3(d,a),
\end{equation}
where $J_1(0,0)=B$, $J_2(0,0)=\beta$ if $j$ exists, and
$J_3(0,0)=-A_1^2$ with $J_3\equiv0$ if $A_1=0$.
Consequently Taylor expansion and \eqref{eq:formal} give
\eqref{eq:leading}, including its derivatives.

\textbf{Step 3. Dependence of the crossing on $\tau$.}
In \eqref{eq:average} substitute \eqref{eq:theta} to get
\begin{equation}\label{eq:KJ}
          \calA_s J=\frac{1}{2\sqrt2}\int\calK(\theta)
                       J(\ell+r_dY,d(1-\tau\theta),a,\eps)\dd\theta ,
\end{equation}
over the interval of \eqref{eq:kernel}. To evaluate the
constant term, keep the prefactors from Step~1 fixed and set
$\tau=0$ in the smooth factors and the kernel. For fixed
$r_d>0$ and $a$, the autonomous solution through $Y=0$
decreases on the whole line from $(M(h-d)-\ell)/r_d$ to
$(L(h-d)-\ell)/r_d$. Its derivative satisfies the variational
equation with initial value $-1/q_a(\ell)$, so $\calK=-Y_\theta$.
Consequently $\calK\dd\theta=-\dd x/r_d$. Reversing the
limits gives exactly \eqref{eq:J0}.

We justify Taylor expansion in \eqref{eq:KJ} separately for
each smooth factor in Step~1. First consider the actual
interval, where $|Y|\le C\sqrt{1+|\theta|}$ by
\eqref{eq:barriers}. At fixed $\theta,a$ the operator
$s\partial_s$ acts on the right side of \eqref{eq:Y} through
\[
                \tfrac12 r_d\partial_{r_d}
                           -\tfrac32\tau\partial_\tau .
\]
The differentiated coefficients are bounded by polynomials in
$1+|\theta|$, since $r_dY$ stays in the box and
$q_a$ is bounded away from zero. By \eqref{eq:propagator}
the propagators are bounded on both sides of $\theta=0$ in
the direction of increasing $|\theta|$. Thus the first two
such derivatives of $Y$
are polynomially bounded in $1+|\theta|$, by variation of constants
with zero initial data. By \eqref{eq:kernel} the corresponding
bounds for $\calK$ are polynomials times $e^{-c|\theta|}$.
The same reasoning includes derivatives in $a$ and one
$\theta$ derivative by the equations. This controls the
derivatives of the integrands after removal of their prefactors.
Put $\Theta=1/(2\tau)$. The endpoints in \eqref{eq:kernel}
are $-\sqrt s(\sigma_\eta-s)\le-3/\tau$ and $1/\tau$, since
$s\le\sigma_\eta/4$. Let $\theta_b$ denote either endpoint
or one of the cutoffs $\pm\Theta$. For $j=1,2$ we have
\[
 |\theta_b|\ge\Theta,\qquad
 |\calD^j\theta_b|\le C|\theta_b|,
\]
because $\calD$ multiplies each power of $s$ by its exponent
and $s^{3/2}\le\sqrt s\,\sigma_\eta/4$ at the left endpoint.
Thus each boundary term from differentiating the tail integrals
over $|\theta|>\Theta$ is bounded, for some fixed $N$, by
\[
 C(1+|\theta_b|)^N e^{-c|\theta_b|}=O(e^{-c'/\tau}).
\]
Here $0<c'<c/2$. Integration of the bounds on the integrands
gives the same estimate for the tails and their first two
$\calD$ derivatives.

On $|\theta|\le1/(2\tau)$ we now treat $r_d,a$ and a variable
$\tau'$ with $|\tau'|\le\tau$ as independent in \eqref{eq:Y}
and \eqref{eq:kernel}. The solutions are uniformly bounded
there. Indeed $1-\tau'\theta\in[1/2,3/2]$, so in either direction
from zero the modulus of $Y$ increases at a uniformly positive
rate for $|Y|$ small, and decreases for $|Y|$ large. Beyond a
fixed distance the variational coefficient in the direction
of integration is at most $-c$, since
$\partial_Y \mathcal F=Y/(1+a)+O(r_d)$ on this bounded set.
By the same differentiation argument, any fixed number of
derivatives in these independent variables of $Y$ have polynomial
bounds in $1+|\theta|$. For $\calK$ there is again the additional
factor $e^{-c|\theta|}$. The estimates hold also at $r_d=0$
and at $\tau'=0$.

\textbf{Step 4. Cancellation of the first variation.}
Let $\mathcal I(\theta,\tau')$ denote the product of $\calK$ with
one of the smooth factors of Step~1, suppressing $r_d$ and $a$.
On $|\theta|\le1/(2\tau)$ we have
\[
 \mathcal I(\theta,\tau)=\mathcal I(\theta,0)+\tau \mathcal I_{\tau'}(\theta,0)
   +\tau^2\int_0^1(1-u) \mathcal I_{\tau'\tau'}(\theta,u\tau)\dd u .
\]
By Step~3 the integrated remainder is $O(\tau^2)$ even after
up to two applications of $r_d\partial_{r_d}$ and
$\tau\partial_\tau$ in any order. The terms from differentiating
the cutoffs $\pm\Theta$ are $O(e^{-c'/\tau})$. At $\tau'=0$
the bounds of Step~3 hold on the whole line, so extending each
of the two Taylor coefficient integrals to $\mathbb R$ also
costs $O(e^{-c'/\tau})$ through the same orders of differentiation.
Since $1/\tau=d^{3/2}/\eps$, we absorb these errors in
$O(\tau^2)$ and keep the closing error $O(e^{-c/\eps})$
in \eqref{eq:slope} separate.
At $r_d=0$ the simultaneous replacement
$(\theta,\tau',Y)\mapsto(-\theta,-\tau',-Y)$ preserves
\eqref{eq:Y} and the value of $\calK$ at corresponding points.
The smooth factor is even in $Y$ there and depends explicitly
on $\theta$ only through $\tau'\theta$. Thus at $r_d=0$ we
have $\mathcal I(-\theta,-\tau')=\mathcal I(\theta,\tau')$, so
$\mathcal I_{\tau'}(\theta,0)$ is odd and its integral vanishes.
By the derivative bounds of Step~3 this integral is $O(r_d)$
for general $r_d$, also after the indicated logarithmic
derivatives. Restoring the $O(V)$ prefactors gives
\eqref{eq:precision}, with the tails and boundary terms
contributing $O(V\tau^2)$. The estimates before multiplication
are uniform for $a$ near zero. The derivatives of $a(s)$
contribute only $O(e^{-c/\eps})$ by Lemma~\ref{lem:match}.

Finally, let $d\to d_1\in(0,d_0]$ and $\eps\to0$. In
\eqref{eq:J0} the normalized integral of the first term
of \eqref{eq:J}, from the odd part $\zeta C(H,a)$ of
\eqref{eq:split}, equals $C(d,a)\to C(d_1)$ by Step~2.
The second term contributes $O(\eps)$ by smoothness.
Since $\tau\to0$, \eqref{eq:precision} gives
$\calA_s J\to C(d_1)$.
\end{proof}

\section{How many local maxima can occur?}\label{sec:count}

There are two ways for the derivative in \eqref{eq:slope} to
vanish. On the logarithmic scale $\calG$ can balance a single
term of $\Pi$. Along a critical sequence satisfying
\eqref{eq:escape} with $w/R_\delta\to\infty$, the exit
contribution is negligible. Then $\Pi=o(V)$, so at least two
terms must cancel to leading order. We count critical points
in both regimes, allowing for multiple roots.

\subsection{The scales of the critical points}
Write $\Pi=\sum b_{ij}d^i\eps^j$ with nonzero coefficients.
Choose $(i_0,j_0)$ minimizing $2i+3j$, taking the largest $i$
in case of a tie, and put
\begin{equation}\label{eq:degree}
 \nu_0=2i_0+3j_0,\quad b_0=b_{i_0j_0},\quad
 s_0=\left((1+\nu_0)R_\delta/\kappa\right)^{2/3},\quad
 M_\eps=|b_0|\delta^{\nu_0}s_0^{i_0}.
\end{equation}
For $0<\alpha<2/3$ define
\begin{equation}\label{eq:edges}
 h_\alpha=\min_{i,j}(j+\alpha i),\qquad
 B_\alpha(u)=\sum_{j+\alpha i=h_\alpha} b_{ij}u^i .
\end{equation}
We use the finitely many $\alpha$ for which $B_\alpha$ has
at least two terms. These correspond to the relevant edges
of the lower Newton polygon. The following test describes the
possibilities near $\Gamma$.

\begin{proposition}\label{prop:count}
Under the local assumptions of Theorem~\ref{th:main}, there is
a fixed neighborhood of $(0,\Gamma)$ in which for all sufficiently
small $\eps$ the following list exhausts the critical points.
\begin{itemize}
\item If $b_0>0$, there is exactly one critical point with
$w\le(2+2n)R_\delta$. It is a nondegenerate maximum, with
\begin{equation}\label{eq:wlog}
       w_{\log}=\log\frac{A_*}{\delta M_\eps}+o(1),\qquad
       d_{\log}=\delta^2(w_{\log}/\kappa)^{2/3}.
\end{equation}
If $b_0<0$ there is no critical point in this range.
\item For each positive root $u_0$ of $B_\alpha$ of multiplicity
$k_0$, fix a sufficiently small closed interval about $u_0$.
There are at most $k_0$ critical points counted with multiplicity
with $d/\eps^\alpha$ in this interval. Any such points satisfy
$d/\eps^\alpha\to u_0$. For a simple root there is exactly one.
It is a nondegenerate maximum if $B_\alpha'(u_0)>0$ and a
nondegenerate minimum if $B_\alpha'(u_0)<0$.
\end{itemize}
The total multiplicity of the positive roots over all the
polynomials in \eqref{eq:edges} is at most two.
\end{proposition}

\begin{proof}
We first localize the critical points on a fixed portion of
the curve of cycles. We then count them on the logarithmic
and algebraic scales.

\textbf{Step 1. A fixed interval of depths.}
Since $B>0$ in \eqref{eq:finite}, we can fix $d_0\in(0,\eta/4)$
small enough that $C(d)>0$ for $0<d\le d_0$. Consider the
sections \eqref{eq:others} together with \eqref{eq:srange}
truncated at $d=d_0$. For all small $\eps$ they cover every
pair in some fixed neighborhood of $(0,\Gamma)$. Otherwise we
could choose uncovered pairs approaching $(0,\Gamma)$ as
$\eps\to0$, contrary to Lemma~\ref{lem:charts} and the necessity
of $d\to0$ on the crossing section.

We next show that any critical sequence on this union
satisfies \eqref{eq:escape}. Indeed bounded $s$ and both
other sections are excluded by \eqref{eq:Ps} and
\eqref{eq:signother}. If $d\to d_1\in(0,d_0]$, then $\calG\to0$
by \eqref{eq:mass} and $\calA_s J\to C(d_1)>0$ by
Proposition~\ref{prop:average}. Hence $T_w<0$ eventually, ruling
out a critical sequence with this limit. In particular $T_w<0$
at $d=d_0$ for small $\eps$. On each of the scales below we
have $d\to0$. By \eqref{eq:approach} the critical points we
find there eventually lie in the fixed neighborhood.

\textbf{Step 2. Logarithmic scale.}
Suppose \eqref{eq:escape} holds with $w=O(R_\delta)$.
Then
\[
       \Pi\sim b_0\delta^{\nu_0}s^{i_0},\qquad
       V\sim |b_0|\delta^{\nu_0}s^{i_0}.
\]
Indeed $d^i\eps^j=\delta^{2i+3j}s^i$, where $s\to\infty$
at most as a power of $R_\delta$. Thus the smallest $2i+3j$
dominates, and among terms of this degree the largest $i$
dominates. At a zero of $T_w$, by \eqref{eq:slope},
\eqref{eq:sharp} and Proposition~\ref{prop:average}, we must
therefore have $b_0>0$. Taking logarithms gives
\[
       w=(1+\nu_0)R_\delta-i_0\log s+\log(A_*/b_0)+o(1).
\]
Thus $s\sim s_0$ and \eqref{eq:wlog} is necessary. Since
$\nu_0\le 2n$, every such zero has $w<(2+2n)R_\delta$. Conversely,
when $b_0>0$, write $w_0=\log(A_*/(\delta M_\eps))$. On every
bounded interval of $v$,
\begin{equation}\label{eq:logprofile}
             \frac{T_w(w_0+v)}{2M_\eps}\longrightarrow e^{-v}-1
                                           \quad\text{in }C^1(v).
\end{equation}
For convergence of the derivative we use \eqref{eq:logs} and
$\partial_w=(\sqrt2 s^{3/2})^{-1}\calD$ in
\eqref{eq:precision}--\eqref{eq:leading}. The limit changes
sign at $v=0$ and has strictly negative derivative there.
Since every zero on this scale satisfies $w-w_0=o(1)$,
there is exactly one, and $T_{ww}<0$ at that zero.

\textbf{Step 3. Algebraic scales.}
Let $w/R_\delta\to\infty$. By \eqref{eq:mass} the function
$\calG$ and its first two $\calD$ derivatives are smaller
than any power of $\eps$, since derivatives of $\log k$ have
polynomial bounds. Since $V\ge B\delta^{2n}$, we must have
$\Pi=o(V)$ at a critical point.
Pass to a subsequence with $\log d/\log\eps\to\alpha\in[0,2/3]$.
At $\alpha=0$ the unique leading term is $B d^n$. At
$\alpha=2/3$ the term indexed by $(i_0,j_0)$ still dominates
since $s\to\infty$ more slowly than any power of $1/\eps$.
Both alternatives contradict $\Pi=o(V)$.

For $0<\alpha<2/3$ write $u=d/\eps^\alpha=\eps^{o(1)}$.
In $d^i\eps^j=\eps^{j+\alpha i}u^i$ only the terms minimizing
$j+\alpha i$ can compete. If $u$ tends to zero or infinity,
the lowest or highest power of $B_\alpha$ dominates, respectively.
Thus after extraction $u\to u_0>0$ with $B_\alpha(u_0)=0$.

Conversely, on each compact interval of $u>0$ at
$d=\eps^\alpha u$, we have $\calD=u\,d/du$ and
\begin{equation}\label{eq:edgeconv}
 \frac{T_w}{2\eps^{h_\alpha}}\longrightarrow -B_\alpha(u)
                                         \quad\text{in } C^2(u)
\end{equation}
by \eqref{eq:slope} and Proposition~\ref{prop:average}.
Since $\Pi$ has at most three terms, there are at most two
binomial edges or one trinomial edge. Dividing by the lowest
power and differentiating shows that a binomial has at most
one positive root and a trinomial at most two, counting
multiplicities. In particular $k_0\le2$.

On a sufficiently small closed interval about $u_0$,
$B_\alpha^{(k_0)}$ has a strict constant sign. By
\eqref{eq:edgeconv} the derivative of order $k_0$ on the left
has the opposite sign throughout that interval. Rolle's theorem
then bounds the number of zeros, counted with multiplicity, by
$k_0$. At a simple root the opposite endpoint signs give
existence, and the sign of $-B_\alpha'(u_0)$ determines the
type since $w$ increases with $u$. The preceding subsequence
argument excludes any other zeros for all sufficiently small $\eps$.
\end{proof}

\subsection{Consequences for extrema}
We orient the compact curve formed by \eqref{eq:others} and
\eqref{eq:srange} up to $d_0$ in order of increasing $e$,
decreasing $z$ and increasing $s$. The period increases at the
initial end and decreases at the final end. By
Proposition~\ref{prop:count} its derivative has at most three
zeros counted with multiplicity. If $b_0>0$, the zero of $T_w$
at $w_{\log}$ is simple by the $C^1$ convergence in
\eqref{eq:logprofile}. If $b_0<0$, there is no zero on this
scale. On the algebraic scales each zero has multiplicity
at most two by \eqref{eq:edgeconv}, and a double zero gives
no change of sign.

It follows that there are one or two maxima, all interior and
nondegenerate. At each of them the bias is a regular coordinate
by Proposition~\ref{prop:projection}, and
$T_{aa}=T_{ss}/(da/ds)^2<0$. This proves the
count in Theorem~\ref{th:main}. It also completes the proof of
Theorem~\ref{th:lift} by Proposition~\ref{prop:limit}.

If $n=0$, then $\Pi=B>0$. Only \eqref{eq:wlog} applies and
$w_{\log}=R_\delta+O(1)$. By \eqref{eq:min},
\[
             (\ell-\min x)^3\sim(2d_{\log})^{3/2}
                   =3\eps w_{\log}\sim\eps\log(1/\eps),
\]
proving \eqref{eq:excursion}. When there are two maxima
the first must be \eqref{eq:wlog}. The intervening minimum
and the second maximum must both arise from \eqref{eq:edgeconv}.

\section{Strict comparison of two maxima}\label{sec:order}

If the period has two local maxima, which is higher?
We compare the slow period $P_{\log}$ at \eqref{eq:wlog}
with $P_{\rm deep}$ at the second maximum by integrating the
period derivative between the two depths. When all three terms
lie on a single edge, the leading integral can vanish. In that
case the lower limit of integration can decide the ordering.

\subsection{The leading difference}
The intervening minimum and the second maximum together
require two positive edge roots counted with multiplicity.
Thus all three terms of \eqref{eq:poly} must be present with
$0<m<n$. There are either two binomial edges or a single
trinomial edge. As $\alpha$ decreases from $2/3$ to zero, the
minimizing power $i$ goes from $0$ to $n$ through $m$, with
all three tied in the single-edge case. For the logarithmic
maximum we need $b_0=\gamma>0$, so $M_\eps=\gamma\eps^{p+1}$.
Since $B>0$, a positive root then requires $\beta<0$.

Let $\alpha$ be the smaller of the two edge exponents, or the
unique exponent if there is just one. Then
\begin{equation}\label{eq:lastedge}
 \alpha=\frac1{n-m},\qquad h_\alpha=\alpha n\le p+1,\qquad
 \frac{d_{\rm deep}}{\eps^\alpha}\longrightarrow u_+ ,
\end{equation}
where $d_{\rm deep}$ is the depth at $P_{\rm deep}$ and
$u_+$ is the largest positive root of $B_\alpha$. Indeed the
last edge satisfies $\alpha n=1+\alpha m$, and the smallest
exponent gives the greatest depth as $\eps\to0$. On that scale
the larger depth corresponds to the larger root if there are
two. We also allow sequences along which a double root splits
into a minimum and a maximum.

For $u$ in a compact subinterval of $(0,\infty)$ we claim
\begin{equation}\label{eq:primitive}
 \frac{P(\eps^\alpha u)-P_{\log}}{\eps^{h_\alpha+3\alpha/2}}
       \longrightarrow -2\sqrt2\int_0^u\sqrt v\,B_\alpha(v)\dd v
\end{equation}
uniformly, using $d$ as the argument of $P$. Indeed
\eqref{eq:w} and \eqref{eq:slope} give
\begin{equation}\label{eq:integrated}
 P(d)-P_{\log}
 =2\eps\int_{w_{\log}}^{w(d)}\calG\dd w
      -2\sqrt2\int_{d_{\log}}^d \sqrt t\,\calA_{t/\delta^2}J\dd t
      +O(e^{-c/\eps}).
\end{equation}
Let $d=\eps^\alpha u$ with $u$ in a fixed interval
$[u_1,u_2]\subset(0,\infty)$. For $d_{\log}\le t\le d$ we have
\[
 \frac{t}{\delta^2}\ge\frac{d_{\log}}{\delta^2}\to\infty,
 \qquad t\le\eps^\alpha u_2\to0 .
\]
Thus \eqref{eq:escape} holds along every such sequence of depths,
even if $t/\eps^\alpha\to0$. By \eqref{eq:logs} we have
$\partial_w\log\calG\le-1/2$ uniformly for
$w_{\log}\le w\le w(d)$ when $\eps$ is small.
Since $\calG(w_{\log})\sim M_\eps$, the exit contribution satisfies
\[
 0\le 2\eps\int_{w_{\log}}^{w(d)}\calG\dd w
 \le 4\eps\calG(w_{\log})=O(\eps^{p+2}).
\]
This is negligible since $h_\alpha+3\alpha/2<p+2$ by
\eqref{eq:lastedge}. In the second integral
$V=O(\eps^{h_\alpha})$ uniformly up to $d=\eps^\alpha u$.
By Proposition~\ref{prop:average} we may replace the average
by $\Pi$ to leading order. Substituting $t=\eps^\alpha v$ and
using $d_{\log}/\eps^\alpha\to0$ proves \eqref{eq:primitive}.

The sign in \eqref{eq:primitive} gives the following alternatives.
For two distinct edges, $B_\alpha(v)=B v^n+\beta v^m<0$ on
$(0,u_+)$, so the deeper maximum is strictly higher. For a
double root on a single edge, $B_\alpha$ is positive on
$(0,u_+)$, so any maximum arising from a split of the root
is strictly lower. There remains a single edge with two
simple positive roots. Here too the sign of the limiting
integral at $u_+$ decides the ordering unless it vanishes.

\subsection{When the leading integral vanishes}
Suppose the single edge has two simple positive roots. In this
case the three terms have the same exponent, so for the integer
$q=n-m\ge2$ we have
\begin{equation}\label{eq:resonance}
            \alpha=1/q,\qquad m=pq,\qquad n=(p+1)q.
\end{equation}
Set $\lambda=\eps^{1/q}$. To compare heights we keep the full
integral \eqref{eq:J0} and replace the bias by its common
expansion \eqref{eq:formal} of order $n$. Define
\begin{equation}\label{eq:primitive0}
 H_0(\lambda,u)=-2\sqrt2\int_0^u\sqrt v\,
      \frac{J_0(\lambda v,\bar a_n(\lambda^q),\lambda^q)}
           {\lambda^n}\dd v .
\end{equation}
It is smooth up to $\lambda=0$ for $u>0$, with
$H_0(0,u)=-2\sqrt2\int_0^u\sqrt v\,B_\alpha(v)\dd v$.
Indeed the three prefactors in \eqref{eq:Jform} become
$\lambda^n v^n$, $\lambda^n v^m$ and
$\lambda^n(a_p+O(\lambda^q))$, respectively, by
\eqref{eq:resonance}. The quotient in \eqref{eq:primitive0}
is therefore smooth even at $(\lambda,v)=(0,0)$. Now
$\partial_u H_0(0,u_+)=0$ and
$\partial_u^2 H_0(0,u_+)=-2\sqrt{2u_+}\,B_\alpha'(u_+)<0$.
On a small fixed closed interval $I_+$ about $u_+$, the
second derivative stays negative for small $\lambda$.
By the implicit function theorem the maximum on $I_+$ is
attained at the unique smooth continuation of $u_+$. Denote
the maximum value by $H_+(\lambda)$.

The Taylor expansion of $H_+$ involves integer powers of
$\lambda$. The other endpoint in \eqref{eq:integrated}
contributes a logarithmic term between two consecutive powers
of $\lambda$ in the period difference.

\begin{lemma}\label{lem:ordering}
In the case \eqref{eq:resonance} with two simple positive roots,
\begin{equation}\label{eq:ordering}
 P_{\rm deep}-P_{\log}
 =\lambda^{n+3/2} H_+(\lambda)
       +2\gamma\eps^{p+2}w_{\log}(1+o(1)).
\end{equation}
\end{lemma}

\begin{proof}
We evaluate \eqref{eq:integrated} at $d=\lambda u$ uniformly
for $u\in I_+$. As in the proof of \eqref{eq:primitive}, the
exit contributes $O(\eps^{p+2})$. Throughout the second
integral $V=O(\eps^{p+1})$ and $\tau=\eps/t^{3/2}$ at depth
$t$. Thus replacing $\calA_{t/\delta^2}J$ by $J_0$ gives an
integrated error bounded by
\[
 C\eps^{p+1}\int_{d_{\log}}^{\lambda u}
     \sqrt t\left(\frac{\eps}{t}+\frac{\eps^2}{t^3}\right)\dd t
 \le C'\eps^{p+2}\left(\sqrt\lambda+\frac1{w_{\log}}\right)
\]
by \eqref{eq:precision} and $d_{\log}^{3/2}=\eps w_{\log}/\kappa$.
Replacing the closing bias in $J_0$ by $\bar a_n$ costs
$O(\eps^{n+1}\lambda^{3/2})=o(\eps^{p+2})$ by smoothness of
$J_0$ and \eqref{eq:formal}.

We now extend the integral of $J_0(t,\bar a_n,\eps)$ down to
zero. With its prefactor this gives
$\lambda^{n+3/2}H_0(\lambda,u)$. To recover the actual lower
limit we must add back a positive term. Indeed,
$d_{\log}/\lambda\to0$ and the quotient in \eqref{eq:primitive0}
tends to $\gamma$ at $(\lambda,v)=(0,0)$. Thus
$J_0(t,\bar a_n,\eps)\sim\gamma\eps^{p+1}$ uniformly on
$0\le t\le d_{\log}$, and the correction is
\[
 2\sqrt2\int_0^{d_{\log}}\sqrt t\,J_0(t,\bar a_n,\eps)\dd t
        \sim\frac{4\sqrt2}{3}\gamma\eps^{p+1}d_{\log}^{3/2}
        =2\gamma\eps^{p+2}w_{\log}.
\]
By \eqref{eq:edgeconv}, $\max_{u\in I_+}P(\lambda u)=P_{\rm deep}$.
The correction is independent of $u$, and the error bound
holds uniformly on $I_+$. Thus taking maxima on both sides
preserves the error bound and gives \eqref{eq:ordering}.
\end{proof}

Since $\eps^{p+2}=\lambda^{n+q}$, the exponents satisfy
\[
     n+\tfrac32+(q-2)<n+q<n+\tfrac32+(q-1).
\]
In \eqref{eq:ordering} the sign of the first nonzero
$H_+^{(j)}(0)$ with $0\le j\le q-2$ therefore decides which
peak is higher. If all these derivatives vanish, smoothness gives
$H_+(\lambda)=O(\lambda^{q-1})$ and the positive logarithmic
term decides in favor of the deeper peak.

\subsection{From the highest local peak to the global maximum}
The period attains its maximum on the compact curve used in
Proposition~\ref{prop:count} at an interior point. If there
are two peaks, their heights differ for all sufficiently small
$\eps$. Indeed, any sequence of equal heights would contradict
either \eqref{eq:primitive} or, in the case of cancellation,
\eqref{eq:ordering} with the comparison through degree $q-2$.

By Step~1 of the proof of Proposition~\ref{prop:count}, every
critical sequence on the curve satisfies \eqref{eq:escape}.
Since $d\to0$, \eqref{eq:approach} gives convergence to
$(0,\Gamma)$. In particular the highest peak eventually lies
in the fixed neighborhood $U$. Every pair in $U$ belongs to
the curve, so the maximum in $U$ is unique.

For the global assertion in Theorem~\ref{th:main} assume now
\eqref{eq:gaps}. The slow period of the highest peak tends to
$P_0$ by \eqref{eq:weighted}. By Proposition~\ref{prop:gap}
there is a fixed $\nu>0$ such that $P\le P_0-\nu$ for every
pair outside $U$ with $a\in I$ and all sufficiently small
$\eps$. Hence the peak in $U$ is the unique global maximum
on $I$.

\section{The period expansion and two cubic examples}\label{sec:applications}

When two peaks occur, their periods agree through the
logarithmic term despite the strict ordering. We derive the common
expansion, apply it to van der Pol and then construct the
polynomials for which the finer comparison is needed.

\subsection{The common logarithmic term}
It remains to prove \eqref{eq:time} in Theorem~\ref{th:main}.
At any critical point $e^{-w}=O(\delta)$ by
\eqref{eq:wlog} or the algebraic scaling in
Proposition~\ref{prop:count}. Hence $z_\delta=z_*+O(\delta)$
by \eqref{eq:logs}. Applying \eqref{eq:weighted} with $\omega=1$
and $b(z_*)=b_*$ gives
\begin{equation}\label{eq:common}
 T=P_0/\eps-\Delta(h-d)/\eps+\Lambda b_*/\delta
                       +(G+K_f\Lambda)R_\delta+O(1).
\end{equation}
The difference of the branch densities is $2\sqrt{2D}\,C(D)$
at height $h-D$, so
\[
           \Delta(h-d)=\frac{2\sqrt2 B}{n+3/2}d^{n+3/2}
                                      +O(d^{n+5/2}).
\]
If $n=0$, then $B=G$ and the only critical point has
$w=R_\delta+O(1)$. Hence $\Delta(h-d)/\eps=2G R_\delta+O(1)$,
changing the logarithmic coefficient from $G+K_f\Lambda$
to $K_f\Lambda-G$.

If $n\ge1$, then $G=0$ and $d^{n+3/2}=o(\eps)$ at every
critical point. On the logarithmic scale this follows from
\eqref{eq:wlog}. On an edge we have $\alpha n\ge h_\alpha\ge1$,
since at least one minimizing term in \eqref{eq:edges} has
$j\ge1$. Thus $\alpha(n+3/2)>1$. Substitution in
\eqref{eq:common} proves \eqref{eq:time}.

\subsection{The longest period in the van der Pol system}
For $F=x^2/2+x^3/3$ we have
$\ell=-1$, $h=1/6$, $L(0)=-3/2$, $r=1/2$.
With $\psi=x$ the two time densities separate to first order
in the distance between the branches. We check all competitors
on the bias half-line.

To compare the bias with the classical canard expansion, put
$u=2x+1$, $Y=8y-2/3$, $c=1+2a$ and $\hat\eps=16\eps$.
In time $t/4$ the equations are those of Br{\o}ns
\cite[(8)]{Brons}. With $v=-p/2$, \eqref{eq:p} becomes
$\hat\eps v\,dv/du=(1-u^2)v+c-u$. Thus \eqref{eq:aj}
specializes to the formal recursion in
\cite[(E), (1)]{Matzinger}. The expansion of the canard point
$c=1-\hat\eps/8-3\hat\eps^2/32+O(\hat\eps^3)$
\cite[(9)]{Brons} agrees to this order with the bias of
\emph{every} cycle in Lemma~\ref{lem:match} for this cubic.

Brizard and Carrico \cite[(7)--(9), (68)]{BC} use bias $c$,
$\nu^{-2}=\hat\eps$ and time $t/(4\nu)$. They obtain the same
two bias corrections. Their period divided by $\nu$ is $4P$.
The leading term of their relaxation approximation
\cite[(53)]{BC} tends to $3$ as $c\uparrow1$. Indeed in our
coordinates the two outer arcs at $a=0$ take slow time
$P_{\rm rel}(0)=1/8+5/8=3/4$. The transitory cycle takes longer,
with $4P_0=9/2$.

\begin{proof}[Proof of Corollary~\ref{cor:vdp}]
We first verify the integral tests on $I=[-1/2,1/2]$.
Since $g=-1/x$ increases on the negative half-line,
$\Delta(\lambda)>0$ for $0\le\lambda<h$. Also $g'(-1)=1$,
so $n=0$ and $B=G=1$. At $a=-1/2$ the time on $L$ is at most
$2h=1/3$, whereas the time on $M$ at $a=0$ is
$\int_{-1}^0(1+x)\dd x=1/2$. The time on $R$ is smaller at
$-1/2$ than at zero. This proves \eqref{eq:gaps}.
To cover the rest of the half-line, let $a\ge0$. Multiply
the vector field by the positive factor $\exp(-F''(a)y/\eps)$.
The divergence of the resulting field divided by this factor is
\[
                  -F'(x)-F''(a)(a-x)=-F'(a)-(x-a)^2 .
\]
The divergence has strictly negative integral on every bounded
domain, excluding cycles by Green's theorem. Theorem~\ref{th:main}
therefore covers the full half-line.

Here $p_0=1/(1+x)$ and \eqref{eq:aj} gives
\[
 a_1=-1,\qquad p_1=\frac{x^2+3x+3}{(1+x)^4},\qquad
 a_2=p_0(0)p_1'(0)+p_1(0)p_0'(0)=-12 .
\]
Also
\[
 P_0=\int_{-1}^{1/2}(1+x)\dd x=9/8,\qquad
 P_0^{F'}=\int_{-1}^{1/2}x(1+x)^2\dd x=9/64>0 .
\]
The cycle attracts by Proposition~\ref{prop:projection}.
With $\Lambda=3$ and $K_f=-2/3$, \eqref{eq:time} gives the
claimed expansion. The limit and excursion are given by
Theorem~\ref{th:lift} and \eqref{eq:excursion}.
\end{proof}

\subsection{Two peaks for the same cubic fast equation}\label{sec:polynomial}
We keep $F=x^2/2+x^3/3$ and choose $\psi$ so that the
polynomial in the period derivative is
\begin{equation}\label{eq:target}
          \Pi=d^4-(1+b)\eps d^2+b\eps^2,\qquad 3\le b\le4 .
\end{equation}
At depth $d=\sqrt\eps\,u$ the positive roots in $u$ will be
$1$ and $\sqrt b$. To obtain the coefficient $b$ of $\eps^2$
we impose $A_1=\sqrt b$ at the upper fold and $a_1=-1$ at
the lower fold. An odd leading term of degree nine in $\zeta$
gives $n=4$. We use higher powers to impose the conditions
at zero while controlling the sign of $\psi$ on the real line.

Put $w_b=\sqrt b$, $c=(1+b)/c_4$ with $c_4=58/15$ from
\eqref{eq:beta}, and set
\begin{align}
 \Phi_b(D)&=-1+w_bD-bD^2+bw_bD^3-(b^2+c)D^4,\notag\\
 C_0&=-\Phi_b(h)-1/16,\qquad C_1=11C_0-7/16,\notag\\
 C_2&=66C_0-113/16+\Phi_b'(h)/2,\label{eq:coeffexample}\\
 W_b(t)&=t^9/16+t^{11}\bigl(C_0+C_1(1-t)+C_2(1-t)^2\bigr),\notag\\
 \psi_b(x)&=\Phi_b(h-F(x))+W_b(x+1).\label{eq:example}
\end{align}
Here $h=1/6$. The term $\Phi_b$ is common to the two branches
at a given height and $W_b$ distinguishes them.
We use the following estimates to choose $I$ for
\textup{(H2)} and \eqref{eq:gaps} and to determine stability
by Proposition~\ref{prop:projection}.

\begin{lemma}\label{lem:example}
For \eqref{eq:example}, $\psi_b=x+O(x^3)$ at zero,
$x\psi_b(x)>0$ for $x\ne0$ and $\psi_b(x)\to\pm\infty$
as $x\to\pm\infty$, respectively. For all $0<y<h$ one has
$g(M(y))>g(L(y))$. Moreover $P_0^{F'}<0$.
\end{lemma}

\begin{proof}
We check the sign on each half-line and then estimate the
integral determining stability.

\textbf{Step 1. Negative abscissas.}
For $D\ge0$ we have $\Phi_b(D)<0$ since
$\Phi_b(D)=-(1+(w_bD)^5)/(1+w_bD)-cD^4$.
On $[0,h]$ one has $0<\Phi_b'<3$. Indeed
$w_b-2bD\ge w_b/3$, $4(b^2+c)D^3\le1/3$ and
$3bw_bD^2\le2/3$. Also
$C_0\ge 1-2/6-1/16=29/48$, since $bD^2-bw_bD^3\ge0$
at $D=h$. Thus $0<C_1<11C_0$ and $0<C_2<66C_0$.
For $x<-1$ we have $W_b(x+1)<0$, so $\psi_b(x)<0$.
For $-1\le x<0$, $0\le t=x+1<1$ and
\[
 W_b(t)<1/16+C_0=-\Phi_b(h)
\]
by $1+11v+66v^2\le(1-v)^{-11}$ at $v=1-t$ for $0<t<1$,
and directly at zero. Since $\Phi_b$ increases on $[0,h]$,
we again have $\psi_b<0$. On the branches $M,L$ the two
values of $W_b$ have opposite signs, positive on $M$.
Hence $\psi_b(M)>\psi_b(L)$ and the same holds for $g$.

\textbf{Step 2. Expansion at zero and positive abscissas.}
By \eqref{eq:coeffexample} we have
$W_b(1)=-\Phi_b(h)$, $W_b'(1)=1$, $W_b''(1)=\Phi_b'(h)$.
Thus $\psi_b=x+O(x^3)$. We show that all its coefficients
of degrees $3$ through $13$ are positive. For $3\le k\le12$
the coefficient of $x^k$ in $W_b(1+x)$ is
\[
 \tfrac1{16}\binom9k+C_0\binom{11}k
        -C_1\binom{11}{k-1}+C_2\binom{11}{k-2}
 \ \ge\ (C_2-5C_1)\binom{11}{k-2}.
\]
Here $\binom{11}{k-1}/\binom{11}{k-2}=(13-k)/(k-1)\le5$,
with out-of-range binomial coefficients taken as zero.
Since $C_2-5C_1\ge11C_0-78/16>7/4$, the coefficient exceeds
$11\cdot7/4$. The absolute values of the coefficients of
$h-F(x)$ sum to one. Thus multiplication by $h-F(x)$ cannot
increase the largest absolute coefficient. For every positive
power of $h-F(x)$ this coefficient is therefore at most $1/2$.
The contribution of $\Phi_b(h-F(x))$ to any positive degree
is bounded in modulus by $(2+4+8+18)/2=16<11\cdot7/4$.
The coefficient of degree $13$ is $C_2>0$. This proves the
sign and growth assertions.

\textbf{Step 3. Stability integral.}
The coefficient of $x^3$ in $W_b(1+x)$ is
$286 C_0-387/8+11\Phi_b'(h)/2>116$. Hence $\psi_b\ge x+100x^3$
for $x\ge0$. On $[-1,0]$ we have $\psi_b\ge-1$ by the bounds
on $\Phi_b$ and $W_b$. Using $F'=x(1+x)$ and
$(1+x)^2\le 1+5x/2$ for $0\le x\le1/2$, we obtain
\[
 \begin{aligned}
 P_0^{F'}&=\int_{-1}^{1/2}\frac{F'(x)^2}{\psi_b(x)}\dd x\\
 &\le -\frac1{30}+\int_0^{1/2}\frac{x(1+5x/2)}{1+100x^2}\dd x
 \le -\frac1{30}+\frac{\log26}{200}+\frac1{80}<0 .
 \end{aligned}
\]
Here $\int_{-1}^0 x^2(1+x)^2\dd x=1/30$, and the last
bound uses $x^2/(1+100x^2)\le1/100$.
\end{proof}

To compare the peaks we compute the limit $S(b)$ in
\eqref{eq:peakdifference}. At its zero $b=11/3$ in
Figure~\ref{fig:peaks}(b) we need the next term.

\begin{proof}[Proof of Theorem~\ref{th:examples}]
Fix $b\in[3,4]$. By Lemma~\ref{lem:example}, $\psi_b'(0)=1$
and $|\psi_b|$ is bounded away from zero outside any
neighborhood of the origin. Thus \textup{(H2)} holds on a
small fixed interval $I$ about zero. We have $\Delta>0$ on
$[0,h)$, so $P_{\rm rel}(0)=P_0-\Delta(0)<P_0$. By continuity
of $P_{\rm rel}$ at zero we can shrink $I$ to obtain
\eqref{eq:gaps}. We now keep this interval fixed.

At the upper fold, writing $t=x+1$, we have
$H=t^2/2-t^3/3$ and $\zeta=t+O(t^2)$ by \eqref{eq:signed}.
Inverting \eqref{eq:example} there gives
\[
 -1/\psi_b=1+w_b H-cH^4+\zeta H^4+O(t^{10}).
\]
Indeed $\Phi_b(H)$ is the expansion of
$-1/(1+w_bH-cH^4)$ through degree four in $H$, and
$W_b(t)=t^9/16+O(t^{11})$. Thus $n=4$, $B=1$,
$A_1=w_b$, $A_2=A_3=0$ and $A_4=-c$, giving
$\beta=-c c_4=-(1+b)$. At the lower fold $\psi_b=x+O(x^3)$
gives $a_1=-1$ by \eqref{eq:aj}. Hence $\gamma=-A_1^2a_1=b$,
as required in \eqref{eq:target}.

There is a logarithmic maximum with $M_\eps=b\eps^2$ and
$w_{\log}\sim7R_\delta$. The only edge has $\alpha=1/2$ and
$B_\alpha(u)=(u^2-1)(u^2-b)$. Thus there is a minimum at
$d\sim\sqrt\eps$ and a second maximum at $d\sim\sqrt{b\eps}$
by Proposition~\ref{prop:count}. The projection to $a$ is regular
throughout the interval between the two maxima by
Proposition~\ref{prop:projection}, since every sequence in this
interval satisfies \eqref{eq:escape}. All cycles in this interval
repel by the same proposition and Lemma~\ref{lem:example}.

By \eqref{eq:primitive}, $S(b)$ is $-2\sqrt2$ times the integral
\[
 \int_0^{\sqrt b}\sqrt v\,(v^2-1)(v^2-b)\dd v
                   =\frac{8 b^{7/4}}{231}(11-3b).
\]
This proves \eqref{eq:peakdifference}.
For $3\le b<11/3$ the logarithmic maximum is higher, and for
$11/3<b\le4$ the deeper maximum is higher. At $b=11/3$ we have
$q=2$ in \eqref{eq:resonance} and $H_+(0)=0$.
Since $\lambda=\sqrt\eps$, smoothness gives
$\lambda^{n+3/2}H_+(\lambda)=O(\eps^{13/4})$.
Consequently the logarithmic term in \eqref{eq:ordering}
determines the sign and we obtain
\[
                 P_{\rm deep}-P_{\log}
                       \sim 2b\eps^3 w_{\log}>0 .
\]
In each case $b$ is fixed before $\eps\to0$. The global conclusion
follows from Theorem~\ref{th:main}.
\end{proof}

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra, accessed through Codex, was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.


\begin{thebibliography}{99}

\bibitem{BC}
A.~J.~Brizard and D.~L.~Carrico,
\href{https://arxiv.org/abs/2610.36398v1}{\emph{Asymptotic analysis of
the biased van der Pol equation}}, arXiv:2610.36398v1 (2026).

\bibitem{Brons}
M.~Br{\o}ns,
\href{https://doi.org/10.3934/proc.2013.2013.77}{\emph{An iterative
method for the canard explosion in general planar systems}},
Discrete Contin. Dyn. Syst. Suppl. (2013), 77--83.

\bibitem{CFT}
V.~Carmona, S.~Fern\'andez-Garc\'ia and A.~E.~Teruel,
\href{https://doi.org/10.1016/j.physd.2022.133566}{\emph{Birth, transition
and maturation of canard cycles in a piecewise linear system with a flat
slow manifold}}, Physica D \textbf{443} (2023), 133566.

\bibitem{CCX}
H.~Chen, L.~Chen and Y.~Xiao,
\href{https://arxiv.org/abs/2610.13080v2}{\emph{Slow--fast quintic
Li\'enard systems admit at most 2 limit cycles}},
arXiv:2610.13080v2 (2026).

\bibitem{DD}
P.~De Maesschalck and M.~Desroches,
\href{https://doi.org/10.1137/120877386}{\emph{Numerical continuation
techniques for planar slow-fast systems}},
SIAM J. Appl. Dyn. Syst. \textbf{12} (2013), 1159--1180.

\bibitem{DMR}
P.~De Maesschalck, F.~Dumortier and R.~Roussarie,
\href{https://doi.org/10.1016/j.crma.2014.02.008}{\emph{Canard cycle
transition at a slow--fast passage through a jump point}},
C. R. Math. Acad. Sci. Paris \textbf{352} (2014), 317--320.

\bibitem{DMRbook}
P.~De Maesschalck, F.~Dumortier and R.~Roussarie,
\href{https://doi.org/10.1007/978-3-030-79233-6}{\emph{Canard Cycles:
From Birth to Transition}}, Ergeb. Math. Grenzgeb. (3), vol.~73,
Springer, Cham, 2021.

\bibitem{HR}
R.~Huzak and D.~Rojas,
\href{https://doi.org/10.14232/ejqtde.2021.1.16}{\emph{Period function
of planar turning points}},
Electron. J. Qual. Theory Differ. Equ. (2021), no.~16.

\bibitem{KDK}
E.~K\"oksal Ers\"oz, M.~Desroches and M.~Krupa,
\href{https://doi.org/10.1016/j.physd.2017.02.016}{\emph{Synchronization
of weakly coupled canard oscillators}},
Physica D \textbf{349} (2017), 46--61.

\bibitem{KSfold}
M.~Krupa and P.~Szmolyan,
\href{https://doi.org/10.1137/S0036141099360919}{\emph{Extending geometric
singular perturbation theory to nonhyperbolic points---fold and canard
points in two dimensions}}, SIAM J. Math. Anal. \textbf{33}
(2001), 286--314.

\bibitem{KS}
M.~Krupa and P.~Szmolyan,
\href{https://doi.org/10.1006/jdeq.2000.3929}{\emph{Relaxation oscillation
and canard explosion}}, J. Differential Equations \textbf{174}
(2001), 312--368.

\bibitem{Kuehn}
C.~Kuehn,
\href{https://doi.org/10.1142/S0218127410026617}{\emph{From first
Lyapunov coefficients to maximal canards}}, Internat. J. Bifur.
Chaos Appl. Sci. Engrg. \textbf{20} (2010), 1467--1475.

\bibitem{Matzinger}
\'E.~Matzinger,
\href{https://doi.org/10.5802/afst.1010}{\emph{\'Etude des solutions
surstables de l'\'equation de Van der Pol}}, Ann. Fac. Sci. Toulouse
Math. (6) \textbf{10} (2001), 713--744.

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions, Airy functions,
\href{https://dlmf.nist.gov/9.2}{\S9.2},
\href{https://dlmf.nist.gov/9.7}{\S9.7} and
\href{https://dlmf.nist.gov/9.9}{\S9.9}.

\end{thebibliography}
\end{document}